\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,graphicx,color}
\usepackage[margin=28mm,top=28mm,bottom=29mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype}
\definecolor{ink}{gray}{0}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,unicode,pdfdisplaydoctitle,bookmarksnumbered,
  pdfauthor={Kevin Cui},
  pdftitle={Cut-Set Tightness and Sharp Blocklengths in Gray-Wyner Networks with Linear Sources},
  pdfsubject={Network information theory},
  pdfkeywords={Gray-Wyner networks, linear sources, cut-set bounds, blocklength, cross-ratio}]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi

\makeatletter
\def\ps@paper{%
  \def\@oddhead{\normalfont\small\color{ink}\scshape
       Cut-set tightness and sharp blocklengths\hfil\upshape\thepage}%
  \def\@evenhead{\normalfont\small\color{ink}\thepage\hfil\scshape Kevin Cui}%
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{example}{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\comp}[1]{\overline{#1}}
\newcommand{\all}{[4]}
\newcommand{\cR}{\mathcal R}
\newcommand{\cC}{\mathcal C}
\newcommand{\cK}{\mathcal K}
\newcommand{\cS}{\mathcal S}
\newcommand{\src}{\mathsf U}

\newcommand{\Tight}{\mathsf T}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\id}{\mathrm I}

\newcommand{\eqdef}{\mathrel{:=}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ORCID}{0009-0000-7935-6525}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Cut-Set Tightness and Sharp Blocklengths\\[3pt]in Gray--Wyner Networks with Linear Sources\par}
\vspace{1.05em}
{\large Kevin Cui\par}
\vspace{0.25em}
{\small\href{https://orcid.org/0009-0000-7935-6525}{ORCID \ORCID}\par}
\end{center}
\vspace{0.3em}
\begin{abstract}
An encoder observes linear functions of a uniform finite-field vector and sends one description to each nonempty decoder subset.
We characterize the four-decoder sources for which the cut-set inequalities give the entire lossless rate region.
Joint ranks suffice except when the four demand spaces are pairwise complementary.
In this case the largest geometric multiplicity of the cross-ratio operator, computed over the algebraic closure after restriction to the prime field, must be at most one third of its dimension.
Whenever the cuts suffice, linear codes over the prime field attain every feasible rational rate tuple at a blocklength equal to the largest marginal dimension times a common rate denominator.
This bound is sharp even for nonlinear codes with error probability below one ninth.
The converse extends to any number of decoders in a network where a graph specifies which pairs of receivers miss each shared description.
On a face of the cut region, a subspace dimension test gives linear achievability and an exponential converse for arbitrary codes.
With arbitrary sets of missing receivers, linear codes suffice both for zero error at each blocklength and in the rate closure on this face.
For four complementary demands we characterize the face on which one singleton and three incident pair cuts are tight. Arbitrarily close to it, nonlinear coding can strictly improve on linear coding. All proper subproduct rate regions together need not determine the rate region of an independent product.
\end{abstract}
{\small\noindent\textbf{Keywords.}
Gray--Wyner networks, linear sources, cut-set bounds, blocklength, cross-ratio.
\par}

\section{Introduction}\label{s:intro}

Consider a server that sees independent uniform three-bit vectors $X$ and $Y$.
Four clients request $X$, $Y$, $X+Y$ and $X+TY$, respectively.
Here $T$ multiplies by a root of $x^3+x+1$ in the eight-element field.
The server sends one bit to clients $1,3,4$, another bit to $2,3,4$, and two private bits to each client.
Each pair can collectively read six bits, exactly the entropy of the two inputs.
All the single-client bounds hold as well.

Do these cuts characterize the region over all rates? How many samples are needed to realize this particular integer tuple?
The answers are yes and three.
At one sample even nonlinear coding succeeds on at most half the inputs, and at every length not divisible by three the error stays at least $1/9$.

\subsection{Setting and contributions}
In our Gray--Wyner network~\cite{GW}, one encoder serves every nonempty decoder subset. A cut allows a group to pool observations. A decoder has only the descriptions it reads.

\begin{itemize}
\item \emph{Classification and achievability.}
\thmref{th:main} classifies sources for which the fifteen cuts suffice. Otherwise some cut-feasible tuple has exponentially small success probability. When they suffice, length $mD$ works for all rational tuples with common denominator $D$ and largest marginal dimension $m>0$.
\item \emph{Sharp blocklength.}
\thmref{th:delay} gives a six-link family requiring precisely multiples of $mD$ for error below $1/9$, for every field, $m\ge3$ and $D$. For complementary demands, \thmref{th:nine} gives the optimal linear success probability at all rates without pair links. It identifies the only allocations where nonlinear codes could improve it.
\item \emph{A graph criterion for arbitrarily many decoders.}
The converse in the complementary case comes from a seven-link network in which each of three descriptions is hidden from a different pair of leaves.
Allowing any graph of such pairs, \thmref{th:graph} gives the exact rate test on an entire face of the cut region. The test uses the dimensions of images of linear combinations of matrices.
On the triangle of Fig.~\ref{fig:star} it reduces to an eigenvalue multiplicity bound even at unequal rates.
With arbitrary sets of missing vertices, \thmref{th:hyper} proves linear sufficiency in the closure using the entropic form of Marton's conjecture.
\item \emph{All fifteen links.}
For complementary demands, \thmref{th:full} characterizes the entire face where one decoder and each pair containing it meet their cuts with equality.
The result distinguishes sources with identical characteristic polynomials and eigenspace dimensions.
Corollary~\ref{cor:off} separates nonlinear and linear codes arbitrarily near that face as the prime varies. Corollary~\ref{th:product} treats independent products.

\end{itemize}

\subsection{Related work}
The multi-user Gray--Wyner literature includes a common description and one private description per decoder~\cite{TSP}, as well as the full family of subset descriptions considered here~\cite{VAR,HTLE}.
Viswanatha, Akyol and Rose~\cite[Sec.~III]{VAR} give a three-user achievable region using subset typicality.
Hassanzadeh \emph{et al.}~\cite[Sec.~III-A]{HTLE} use the full network in coding for correlated content.
We fix the joint law to a finite linear source, in the sense of~\cite{CKVZ}.
Generalized bounds for broadcast networks combine basic cuts using intersections as well as unions~\cite{SLC}. We characterize the sources for which the ordinary union cuts suffice on this network.

The four-subspace problem is classical in linear algebra~\cite{GP}.
Sun~\cite{Sun} showed how a cross-ratio and the prime subfield affect capacity when three separate encoders observe three lines and a server wants a fourth.
In that four-line problem the cut-set threshold is membership outside the prime subfield.
With one encoder and four decoders the threshold here is degree at least three.
Sun~\cite{SunRelations} also uses the geometry of relations for generic distributed computation.
Our classification treats a fixed source over a fixed field, including nonsemisimple operators.

Blocklength obstructions have precedents in network coding.
Lehman and Lehman~\cite{LL} construct network instances solvable exactly at alphabet sizes that are perfect powers.
Das and Rai~\cite[Th.~1]{DR} exhibit vector-linear solvability precisely at multiples of a prescribed dimension.
Our question concerns a fixed four-decoder incidence pattern and a correlated linear source.
We obtain a uniform upper bound across all rate allocations of every source passing the criterion, a matching necessity example for arbitrary codes, and a constant error gap at every inadmissible length in the six-link family.
The distinction between closure and exact blocklength also matters in zero-error network coding~\cite{LE}.
Our common-rate identity relates the optimal exponent to the amount of extra communication, in the spirit of the connection between strong converses and edge removal~\cite{KK}.

Our proofs combine tests on the demands and their linear relations, an integral decomposition of the cuts, and conditional copies of the code variables. In the last converse we align three conditional output laws to obtain two nested subspaces.

\section{The network and the classification}\label{s:model}

Let $q=p^s$ be a prime power. Write $V$ for a $d$-dimensional space of linear forms over $\F_q$ and let $U_1,\ldots,U_4\le V$ span $V$.
A sample is a uniform element of $V^*$. A decoder may have a zero-dimensional demand.
For $W\le V$, write $Z_W$ for the evaluations on any basis of $W$ and put $Z_i=Z_{U_i}$.
The source is $\src=(U_i)_{i\in\all}$, where $[k]=\{1,\ldots,k\}$ for a positive integer $k$.
For a set $I$ of decoders let
\[
 U_I^{+}=\sum_{i\in I}U_i,\qquad r(I)=\dim U_I^{+},\qquad
 r_i=\dim U_i .
\]
Thus $r(I)$ is the joint entropy of $(Z_i)_{i\in I}$ in base $q$.
Taking the span as the ambient space removes unused source randomness.

A block of length $n$ consists of $n$ independent samples.
For each nonempty $S\subseteq\all$ the encoder sends $M_S$ to all decoders in $S$, with at most $q^{\lfloor nR_S\rfloor}$ values.
Decoder $i$ reconstructs its $n$ copies of $Z_i$ from $(M_S:i\in S)$.
We abbreviate sets by strings of indices, so $R_{13}$ is the rate seen by decoders 1 and 3 on their pair link alone.
All functions may be nonlinear and act across samples.
Randomization cannot increase the maximum joint success probability, since the random seeds can be fixed.

Let $\cR(\src)$ be the closure of the rates achievable with zero error at some finite blocklength.
For $R\in\R_+^{15}$ define
\begin{equation}\label{eq:cuts}
\begin{aligned}
 L_I(R)&=\sum_{S:S\cap I\ne\varnothing}R_S,\\
 \cC(\src)&=\{R\ge0:L_I(R)\ge r(I)\ \forall I\subseteq\all\}.
\end{aligned}
\end{equation}
Write $L_i$ and $L_{ij}$ for singleton and pair cuts.
We say that the cuts are \emph{tight for $\src$}, denoted by $\Tight(\src)$, if $\cR(\src)=\cC(\src)$.
This property quantifies over the entire rate vector.

Let $p_n(R)$ be the maximum probability that all four decoders are correct, and define
\begin{equation}\label{eq:exponent}
\begin{aligned}
 E_{\src}(R)&=\lim_{n\to\infty}-\frac1n\log_q p_n(R),\\
 e_{\rm cut}(R)&=\max_{I\subseteq\all}\{r(I)-L_I(R)\}.
\end{aligned}
\end{equation}
The empty set contributes zero. Concatenation gives $p_{n+n'}\ge p_np_{n'}$, so the limit exists and is the infimum.
Counting the possible outputs at each cut gives $E_{\src}(R)\ge e_{\rm cut}(R)$.

\begin{lemma}[Extra common rate]\label{le:exp}
Let $\mathbf e$ denote the rate vector supported on the link $\all$ with value one.
Then
\begin{equation}\label{eq:public}
 E_{\src}(R)=\min\{u\ge0:R+u\mathbf e\in\cR(\src)\}.
\end{equation}
In particular, the zero-error closure equals the closure of the rates achievable with vanishing probability of joint decoding error.
\end{lemma}
\begin{proof}
A code successful on a fraction $\epsilon$ of the $q^{nd}$ inputs can be made zero-error by covering the whole input space with translates of its success set.
At most $\lceil(nd\log q+1)/\epsilon\rceil$ translates suffice, by choosing uniform independent translations and bounding the expected number of uncovered inputs.
Here $\log$ denotes the natural logarithm.
The encoder sends a covering index on the common link and encodes the translated input.
Each decoder subtracts the corresponding linear output shift.
The index costs $-n^{-1}\log_q\epsilon+o(1)$ per sample, including rounding. Thus $R+E_{\src}(R)\mathbf e$ lies in the closure.

Conversely, if $R+u\mathbf e$ lies in the closure, take a finite zero-error code using at most those rates plus $\epsilon$ per link and repeat it.
At blocklength $N$, split each message into a part fitting the original rate and an excess part.
The product of the excess alphabet sizes is at most $q^{N(u+15\epsilon)+O(1)}$.
Fixing their most frequent joint value leaves a code at $R$ successful on at least the reciprocal fraction.
Let $N$ tend to infinity and then $\epsilon$ decrease to zero.
Vanishing joint error implies a zero exponent and hence membership in the zero-error closure. In the other direction a zero-error block code can be repeated, and taking closures preserves both inclusions.
\end{proof}

\subsection{The criterion}

The criterion begins with two tests on dimensions. The first requires that every group have the maximum rank consistent with its marginal dimensions,
\begin{equation}\label{eq:uniform}
 r(I)=\min\left(d,\sum_{i\in I}r_i\right)\qquad (I\subseteq\all).
\end{equation}
For the second test, relabel the decoders so that $r_1\ge r_2\ge r_3\ge r_4$.
The set $\cS_d$ consists of sorted dimension vectors satisfying at least one of the four conditions below.
\begin{equation}\label{eq:simple}
 \begin{array}{ll}
 \mathrm{(i)}&r_1=r_2=d,\\
 \mathrm{(ii)}& r_1=d,\quad r_3+r_4\le d,\\
 \mathrm{(iii)}& r_1+r_3+r_4\le d,\\
 \mathrm{(iv)}& r_2+r_3+r_4\le d\le r_1+r_2 .
 \end{array}
\end{equation}

One further case requires an operator. The four spaces are \emph{pairwise complementary} if $V=U_i\oplus U_j$ for every $i\ne j$.
In positive dimension each then has dimension $m=d/2$.
Using the first two as axes and the third to identify the axes, we obtain
\begin{equation}\label{eq:graph}
\begin{aligned}
 U_1&=\{(v,0)\},  &U_2&=\{(0,v)\},\\
 U_3&=\{(v,v)\},  &U_4&=\{(v,Mv)\}.
\end{aligned}
\end{equation}
Here $v$ ranges over $\F_q^m$ in each set. The cross-ratio operator $M$ is defined up to similarity and $M,M-\id$ are invertible.
Regard it as an operator $A$ on $b=sm$ prime-field coordinates and put
\begin{equation}\label{eq:k}
 k(A)=\max_{\lambda\in\comp{\F}_p}\dim_{\comp{\F}_p}\ker(A-\lambda\id).
\end{equation}
The dimension is taken after extension to the algebraic closure.
Permuting the labels preserves $k(A)$. Indeed, the three adjacent transpositions in order replace $M$ by $M^{-1}$, $M(M-\id)^{-1}$ and $M^{-1}$ up to similarity.
Each transformation is one-to-one on the spectrum and preserves the corresponding eigenspace dimensions.

\begin{theorem}[Cut-set classification]\label{th:main}
The cuts are tight for $\src$ if and only if \eqref{eq:uniform} holds and at least one of the following conditions is satisfied.
\begin{enumerate}
\item The sorted dimensions belong to $\cS_d$.
\item The four spaces are pairwise complementary, $d>0$, and $3k(A)\le b$.
\end{enumerate}
If the cuts are tight, $E_{\src}(R)=e_{\rm cut}(R)$ at every real budget $R$.
Moreover, for $m=\max_i r_i>0$ and any $R\in\cC(\src)$ with $DR$ integral for some positive integer $D$, a prime-field linear zero-error code exists at blocklength $mD$.
If the cuts are not tight, there is a rational point of $\cC(\src)$ at which $E_{\src}(R)>0$.
\end{theorem}

The classification does not specify the entire rate region of a source that fails the test.
The quantifier over all budgets is essential. The common link alone can always deliver the full source at rate $d$.

\begin{example}[Four lines]\label{ex:lines}
For $X,Y$ uniform independent field elements, consider $X,Y,X+Y,Y+\lambda X$ with $\lambda\ne0,1$. Let $a=[\F_p(\lambda):\F_p]$.
Multiplication by $\lambda$ has $a$ conjugate eigenvalues, each with multiplicity $s/a$, since $\F_q$ is a vector space of dimension $s/a$ over $\F_p(\lambda)$.
Taking the inverse or transpose does not change $k$.
The criterion is exactly $a\ge3$.
For $a\le2$ a separating budget has the $X$ decoder as its center.
The three incident pair links and the other three decoders' private links each have rate $1/3$.
One more link, common to those three other decoders, has rate $2/3$.

Over $\F_{64}$ the degrees of the $62$ allowed slopes are $2,3,6$, with counts $2,6,54$ respectively. Thus exactly two slopes fail the test.

\end{example}

\section{A Sharp Blocklength Obstruction}\label{s:delay}

Two shared descriptions and four private ones suffice for the blocklength lower bound. We give the matching upper bound for every feasible assignment on all fifteen descriptions in Sections~\ref{s:dimension} and~\ref{s:construction}.

Let $X,Y$ be independent uniform vectors in $\F_q^m$ and let $T$ be an invertible $\F_q$-linear map. Consider the demands
\begin{equation}\label{eq:probe}
 X,\quad Y,\quad X+Y,\quad X+TY .
\end{equation}
For a rational $0\le u\le m$, use the rate vector
\begin{equation}\label{eq:probeR}
 R_{134}=R_{234}=u,\qquad R_i=m-u\quad(i\in[4]),
\end{equation}
with all other rates zero. Decoders 1 and 2 each read exactly $m$ units. Every pair reads $2m$, so all cuts hold. Denote by $T_p$ the prime-field representation of $T$. In the factorization $\det(x\id-T_p)=\prod_g g(x)^{a_g}$
the index runs over distinct monic irreducible factors over $\F_p$. Here $a_g$ counts algebraic multiplicity, whereas \eqref{eq:k} concerns geometric multiplicity.

\begin{theorem}[Admissible blocklengths]\label{th:delay}
At the rates \eqref{eq:probeR}, the following are equivalent for every positive integer $n$.
\begin{enumerate}
\item There is a code of length $n$ with joint success probability strictly greater than $8/9$.
\item A zero-error code of length $n$ exists, linear over $\F_p$.
\item $nu$ is an integer and $T_p^{\oplus n}$ has an invariant subspace of codimension $snu$ over $\F_p$.
\item $nu$ is an integer and there are integers $b_g$ satisfying
\begin{equation}\label{eq:spectrum}
 \sum_g b_g\deg g=snu,\qquad 0\le b_g\le na_g .
\end{equation}
\end{enumerate}
\end{theorem}

In particular the test is exact even if the two shared descriptions may depend jointly and nonlinearly on both inputs. The constant $8/9$ is a sufficient threshold. We make no optimality claim for it.

\subsection{A stability lemma for one pair of message values}

Let $G$ be a finite vector space over $\F_p$. For $A\subseteq G$ write $r_A(h)=|A\cap(A+h)|$. This is the number of ordered pairs of elements of $A$ with difference $h$.

\begin{lemma}[Popular differences]\label{le:popular}
Let $A,B,C\subseteq G$ have size at most $L$, where $L\le |G|$ is a power of $p$.
Suppose more than $8L^2/9$ pairs in $A\times B$ satisfy $x+y\in C$. Enlarge $A,B$ arbitrarily to size $L$.
Then
\[
 H_A=\{h:r_A(h)>2L/3\},\qquad
 H_B=\{h:r_B(h)>2L/3\}
\]
are equal subspaces of cardinality $L$.
\end{lemma}
\begin{proof}
Use the enlarged sets. Put $d_x=L-|C\cap(x+B)|$ for $x\in A$.
Thus $\sum_x d_x<L^2/9$.
For $x-x'=h$ the two subsets of $C$ arising from $x,x'$ overlap in at least $L-d_x-d_{x'}$ elements. Therefore $L-r_B(h)\le d_x+d_{x'}$.
Sum over pairs of difference $h$ and also over all pairs to get
\begin{align}
 r_A(h)(L-r_B(h)) &< 2L^2/9,\label{eq:localcorr}\\
 \sum_h r_A(h)(L-r_B(h)) &<2L^3/9 .\label{eq:globalcorr}
\end{align}
The same bounds hold with $A,B$ exchanged.
Write $a=r_A(h)/L$, $b=r_B(h)/L$.
The larger of $a(1-b)$ and $b(1-a)$ dominates both $a(1-a)$ and $b(1-b)$.
Hence each of $a,b$ lies below $1/3$ or above $2/3$, and the two lie on the same side by \eqref{eq:localcorr}.

The common high set $H$ contains zero and is closed under subtraction.
Indeed for $h,k\in H$, $r_A(h-k)\ge r_A(h)+r_A(k)-L>L/3$,
and the dichotomy forces $h-k\in H$.
Also $\sum_h r_A(h)=L^2$ gives $|H|<3L/2$.
For $h\notin H$ we have $L-r_B(h)>2L/3$, so \eqref{eq:globalcorr} gives $\sum_{h\notin H} r_A(h)<L^2/3$.
It follows that $|H|>2L/3$.
An additive subgroup of $G$ is an $\F_p$-subspace, and the only power of $p$ in this interval is $L$.
\end{proof}

\subsection{Proof of the blocklength criterion}

\begin{proof}[Proof of \thmref{th:delay}]
If $nu$ is not integral, the two shared and the first two private alphabets together have at most $q^{2nm-2}$ possible tuples. These determine the full input on the success set, giving joint success at most $q^{-2}$.
Now let $nu$ be integral, write $G=\F_q^{nm}$ as a prime-field space and set
$K=q^{nu}$, $L=q^{n(m-u)}$.
We identify $T_p^{\oplus n}$ with its action on $G$ and write $T_n$.

Suppose the joint success probability exceeds $8/9$. Some fixed pair of shared labels occurs on more than $8L^2/9$ successful inputs since there are at most $K^2$ such pairs.
With these labels fixed, the four private messages allow at most $L$ possible outputs each. Thus there are sets $A,B,C,F$ of size at most $L$ such that those inputs satisfy $x\in A,\quad y\in B,\quad x+y\in C,\quad x+T_ny\in F$.
Pad $A,B$ to size $L$ once.
Apply \lemref{le:popular} first to $A,B,C$ and then to $A,T_n B,F$.
The same $A$ occurs both times and $H_{T_n B}=T_n H_B$.
Consequently $H_A=H_B=T_nH_B$.
The cardinality is $L$, so the codimension is $snu$.

Conversely, for such an invariant subspace $H$, use the two shared labels for $X+H$ and $Y+H$ on the whole block. Decoders 3 and 4 can compute their desired cosets since $T_nH=H$. Each private link supplies the coordinate within that coset using a fixed linear section. All operations are prime-field linear.

Finally, an invariant subspace and its quotient give a block triangular representation of $T_n$. The characteristic polynomial of the quotient yields the necessary bounds in \eqref{eq:spectrum}. For sufficiency, decompose the primary modules into cyclic factors $\F_p[x]/(g^j)$. Each has a quotient $\F_p[x]/(g^i)$ for every $0\le i\le j$, where $i=0$ means the zero quotient. Thus any integer between zero and the sum of the blocklengths for $g$ can be used as its quotient multiplicity. Taking the kernel of the resulting quotient proves the assertion.
\end{proof}

\begin{corollary}[Sharp worst-case blocklength]\label{cor:sharp}
Fix $q=p^s$, $m,D\ge1$ and $sm\ge3$. Among sources with tight cuts and largest marginal dimension $m$, and cut-feasible rates with $DR$ integral, the worst minimum blocklength for success probability greater than $8/9$ is exactly $mD$. The same holds for zero error.
\end{corollary}
\begin{proof}
The upper bound is in \thmref{th:main}.
Identify $\F_q^m$ with $\F_{q^m}$ and take $T$ to be multiplication by an element of degree $sm$ over $\F_p$.
Its characteristic polynomial over $\F_p$ is irreducible of degree $sm$. The four demands \eqref{eq:probe} are pairwise complementary and the maximum geometric multiplicity is one. Thus \thmref{th:main} gives tight cuts.
At $u=1/D$, condition~\eqref{eq:spectrum} is precisely $mD\mid n$.
\end{proof}

For $mD>1$ in this construction, the optimal success probability is one on multiples of $mD$ and at most $8/9$ at all other lengths. It need not converge, even though its exponent is zero.
The invariant-subspace argument also applies if more decoders request $X+T_jY$ for invertible maps $T_j$, read both shared links, and have private rate $m-u$.
Applying \lemref{le:popular} to the same pair of labels forces a \emph{common} invariant subspace for all $T_j$. Such a subspace again suffices by coset coding. This assertion does not require the operators to commute.

\begin{example}[A three-bit delay]\label{ex:binary}
Take $q=2$, $m=3$, $u=1$ and let $T$ multiply by $t$ in $\F_8=\F_2[t]/(t^3+t+1)$.
The first zero-error length is three. The optimal one-sample success probability is $1/2$.

To attain this, send cosets modulo the plane $H=\operatorname{span}_{\F_2}\{1,t\}$.
Use the first three private links for the missing coordinates of the first three outputs.
Given the shared labels the fourth output is uniform on a coset of $H+TH=\F_8$, so its private link can succeed on half of the inputs.

For the small finite converse, fix two shared labels as in the preceding proof.
Each of the four output sets has size at most four. Enlarge the first three to size four and translate the first two to contain zero, adjusting the other two sets by the induced translations.
The exact count below is included to make the finite check reproducible.
For each pair of four-sets $A,B$ containing zero and each four-set $C$, form
\[
 n_z=\sum_{x\in A,\ y\in B}
       {\bf1}_{x+y\in C}{\bf1}_{x+ty=z},\qquad z\in\F_8 .
\]
The best fourth set retains the sum $w$ of the four largest entries.
The counts over $\binom73^2\binom84=85\,750$ choices are
\[
\begin{array}{c|rrrrrr}
 w&0&4&5&6&7&8\\ \hline
 \#&7&4536&18592&34496&24976&3143 .
\end{array}
\]
For direct enumeration, label $x_0+x_1t+x_2t^2$ by $x_0+2x_1+4x_2$.
Addition is bitwise exclusive-or and the images under multiplication by $t$, in order from 0 to 7, are $0,2,4,6,3,1,7,5$.
Thus each shared label pair contributes at most eight inputs and there are at most four pairs, giving $32/64$.
Only this numerical example uses enumeration.
\end{example}

\subsection{Arbitrary private, triple and common rates}\label{s:nine}

The same obstruction controls a larger family, even for sources that fail \thmref{th:main}.
Suppose $T-\id$ is also invertible, so any two demands in \eqref{eq:probe} are complementary.
Allow all nine links of sizes one, three and four at arbitrary rates, with pair rates zero.
Write $\bar i=\all\setminus\{i\}$.
At a fixed length $n$, put $N=nm$ and measure capacities in whole $\F_q$ symbols,
\[
 P_i=\lfloor nR_i\rfloor,\quad
 \tau_i=\lfloor nR_{\bar i}\rfloor,\quad
 C=\lfloor nR_{\all}\rfloor+\sum_i\tau_i .
\]
The private shortfalls are $h_i=(N-P_i)_+$.
Let $\delta$ be the smallest nonnegative integer such that $c=C+\delta$ satisfies
\begin{equation}\label{eq:residual}
 h_i+\tau_i\le c,\qquad h_i+h_j\le c\quad(i\ne j).
\end{equation}
Thus $\delta$ is the largest deficit in the integer cut bounds. A pair sees all shared symbols, larger groups require the same rank as a pair, and truncating private capacities to $N$ does not affect the maximum deficit, by the singleton cuts.

\begin{theorem}[Nine links at finite length]\label{th:nine}
Let $p_n^{\rm lin}$ denote the optimum joint success probability with prime-field linear encoding and decoding.
For the above rates,
\begin{equation}\label{eq:nine}
 p_n^{\rm lin}(R)=p_n(R)=q^{-\delta}
\end{equation}
except in the following case. All $h_i$ equal some $h$, $c=2h$, and $T_p^{\oplus n}$ has no invariant subspace of codimension $sh$.
In this case
\begin{equation}\label{eq:ninegap}
 p_n^{\rm lin}(R)=p^{-1}q^{-\delta}
 \le p_n(R)\le (8/9)q^{-\delta}.
\end{equation}
In particular $E_{\src}(R)=e_{\rm cut}(R)$ throughout this family of rates.
\end{theorem}
\begin{proof}
Counting across the most deficient cut gives $p_n\le q^{-\delta}$.
When $c=2h$ and all shortfalls equal $h>0$, fix every shared description.
Each decoder then has at most $L=q^{N-h}$ possible outputs.
If there is no invariant subspace of the specified codimension, the argument using \lemref{le:popular} in the proof of \thmref{th:delay} bounds the number of successes for these labels by $8L^2/9$.
There are at most $q^C$ label tuples and $q^CL^2=q^{2N-\delta}$.
This proves the improved upper bound.

Give the encoder $\delta$ extra common symbols. The following construction accounts for which shared descriptions each decoder actually sees.
Choose subspaces $W_i\le U_i^{\oplus n}$ of dimensions $h_i$ whose sum has dimension at most $c$.
Embed their sum in an abstract $c$-dimensional space $W$, with a fixed projection back onto the sum.
Select a basis of $W^*$ with $\tau_i$ of its vectors in $W_i^\perp$ reserved for the link $\bar i$ and the rest unrestricted.
Such a basis exists by Rado's independent transversal theorem~\cite{Rado}.
Indeed, $c-h_i\ge\tau_i$, and any two distinct annihilators sum to $W^*$ because $W_i\cap W_j=0$.
These inequalities check every subfamily of the basis positions, including those with unrestricted choices.

Transmit the evaluations of the corresponding dual basis of $W$ after projection.
Every element of $W_i$ has coefficient zero at each position missed by decoder $i$, so that decoder recovers all its evaluations on $W_i$.
The private link supplies a complementary basis in its demand space.
The argument also works over $\F_p$ with all dimensions and capacities multiplied by $s$.

It remains to choose the $W_i$.
Outside the case $h_1=h_2=h_3=h_4=c/2$, order the shortfalls decreasingly and normalize the block demand spaces as in \eqref{eq:graph}, writing $B$ for the resulting slope on $\F_q^N$.
Set $\ell=\min\{N,\max\{h_1,h_4+1\}\}$.
Then $\ell+h_2\le c$ by \eqref{eq:residual} and integrality.
Choose $H$ of dimension $h_4$ with $\dim(H+BH)\le h_4+1$.
To do so, take complete cyclic summands in a rational canonical basis followed, if necessary, by an initial segment of the next cyclic basis.
Only the last vector of this segment can leave the chosen span under $B$.

Choose a space $A$ of dimension $\ell$ containing $H+BH$ and $D\le A$ of dimension $h_2$ containing $BH$.
Take $A_1\le A$ of dimension $h_1$ and $J\le D$ of dimension $h_3$.
The four spaces
\[
 A_1\times0,\quad 0\times D,\quad
 \{(v,v):v\in J\},\quad \{(v,Bv):v\in H\}
\]
all lie in $A\times D$, as required.

In the remaining case work in the original labeling over $\F_p$.
If there is an invariant subspace of codimension $sh$ in the value space, its annihilator $K$ has dimension $sh$ and is invariant for the transpose on the space of forms.
Restricting the two axes, the diagonal and the graph of this transpose to $K$ gives the required four spaces inside $K\times K$.
If there is no such subspace, adding \emph{one} more common prime-field symbol makes the preceding unequal-capacity construction applicable over $\F_p$.

Finally, suppress all added symbols and have every decoder use zero for the missing values.
The resulting linear code succeeds at least whenever these symbols vanish, a fraction at least $q^{-\delta}$ or $p^{-1}q^{-\delta}$, respectively.
A linear code has success probability an integral power of $p$, since its success set is a subspace.
The strict loss in the exceptional case therefore gives the asserted exact linear optimum.
Taking normalized logarithms proves the exponent identity since $\delta/n\to e_{\rm cut}(R)$.
\end{proof}

The invariant-subspace test again uses \eqref{eq:spectrum}, now with right side $sh$.
On this nine-link family a cut-feasible rational tuple with $DR$ integral always admits zero error at length $mD$ for any complementary source.
Indeed, $\delta=0$ and each shortfall is then a multiple of $m$, so whole copies give the required invariant subspace.
Consequently, for a complementary source any cut-feasible tuple outside the rate region must use at least one pair link.

\section{Obstructions from groups and linear relations}\label{s:obstructions}

\paragraph{Conventions for the proof.}
For a fixed block code of positive success probability, use the uniform distribution on its success set and write $\eta=-n^{-1}\log_q\Pr(\text{success})$.
We suppress block superscripts and divide all entropies by $n$.
The total entropy is $d-\eta$ and for every space $W\le V$,
\begin{equation}\label{eq:deficit}
 \dim W-\eta\le H(Z_W)\le\dim W .
\end{equation}
This follows by completing a basis of $W$.
On this distribution every demanded output is a deterministic function of the corresponding received messages.
Each rate tuple in a converse argument has its own success distribution.

\subsection{Information shared by several groups}

For a collection of links $\mathcal A$, write $R(\mathcal A)=\sum_{S\in\mathcal A}R_S$.
A group reads a link if at least one of its members reads it.
The following inequality also applies when we discard links outside the groups under study.

\begin{lemma}[Common functions]\label{le:common}
Let $\mathcal A$ be a set of links whose messages together determine the full source on the success set.
Suppose each of $t\ge2$ groups can recover $Z_W$ from the messages in $\mathcal A$ that it reads.
Let $\mathcal B\subseteq\mathcal A$ consist of the links read by all $t$ groups.
Then
\begin{equation}\label{eq:common}
 R(\mathcal B)+(t-1)R(\mathcal A)\ \ge\
 \dim W+(t-1)d-t\eta .
\end{equation}
\end{lemma}
\begin{proof}
Let $C$ collect the messages in $\mathcal B$.
Assign every other link in $\mathcal A$ to one group missing it, giving tuples $N_1,\ldots,N_t$.
Write $N_{-i}$ for all tuples except $N_i$, and $N$ for all of them.
As $(C,N_{-i})$ determines $Z_W$,
\begin{align*}
 & (t-1)\sum_i H(N_i\mid C)\\
 &\ge \sum_i H(N_{-i}\mid C)\\
 &=tH(Z_W\mid C)+\sum_i H(N_{-i}\mid Z_W,C)\\
 &\ge H(Z_W\mid C)+(t-1)H(N\mid C).
\end{align*}
For the last inequality expand each term in the same order.
Each tuple occurs $t-1$ times and conditioning on all its predecessors can only reduce its entropy.
Use that $Z_W$ is determined by $(C,N)$.
Adding $tH(C)$ and applying \eqref{eq:deficit} proves the claim.
\end{proof}

For a message $C$ of rate $v$, the function $f_C(W)=\dim W-H(Z_W\mid C)$
is monotone and supermodular on subspaces.
Monotonicity follows by bounding the entropy of extra coordinates.
Supermodularity follows from the entropy chain rule since $Z_{U\cap W}$ is a function of both $Z_U$ and $Z_W$.
In particular $f_C(V)\le v+\eta$ and $H(C\mid Z_W)\le v-f_C(W)+\eta$.
If decoder $i$ reads exactly $r_i$ units including $C$, then $f_C(U_i)\ge v$.
For two such decoders,
\begin{equation}\label{eq:sat}
 H(C\mid Z_{U_i\cap U_j})\le 2\eta .
\end{equation}
Indeed $f_C(U_i\cap U_j)\ge 2v-f_C(V)$.

\begin{lemma}[Joint rank is necessary]\label{le:uniform}
If \eqref{eq:uniform} fails, there is a cut-feasible rate tuple with a positive success exponent.
\end{lemma}
\begin{proof}
Order the decoders of a rank-deficient set and stop at the first dependence.
This gives disjoint nonempty groups $A,B$ of ranks $a,b$ whose spans intersect in dimension $z>0$ and whose union has rank $a+b-z<d$.
Set $v=(a+b-d)_+$, so $z>v$.
Use rate $v$ on the common link, $a-v$ on $\comp B$ and $d-a$ on $\comp A$.
Every member of $A$ reads $a$ units and every member of $B$ reads at least $b$. A set meeting both groups or containing an outside decoder reads all $d$ units.
Only the common link is read by both groups.
Apply \lemref{le:common} to their intersection to obtain $2\eta\ge z-v$.
\end{proof}

\subsection{A three-group obstruction}

For the rest of this section assume \eqref{eq:uniform}.
It implies that for disjoint groups $A,B$ the rank of their union is $\min(d,r(A)+r(B))$.

\begin{lemma}\label{le:primal}
Suppose there are three disjoint groups of ranks $a\le b\le c<d$ with $a+b>d$.
Some cut-feasible rate tuple has a positive success exponent.
\end{lemma}
\begin{proof}
Give all members of each group the same links and give each unused decoder a separate description of the full source.
It suffices to check the three group cuts and their unions, since each subset of decoders has demand rank at most that of the groups it meets.
Only the group links are used in the converse. Each pair of groups spans $V$.

Let $z$ be the dimension of the intersection of the three group spans.
Use a link common to the groups of rate $u=a+b-d$, and three separate links of rates $a-u,b-u,c-u$.
All cuts hold.
The common message has $f_C$ at least $u$ on all three spans.
Two applications of supermodularity yield $z\ge u-2\eta_1$.

In a second allocation take a common link of rate $v=(a+b+c-2d)_+$.
Distribute $d-v$ among the three pair links, giving the pair opposite a group of rank $a_i$ at most $d-a_i$.
This is possible since the three upper bounds sum to $3d-a-b-c\ge d-v$.
The single cuts hold and each pair reads all $d$ units.
Now \eqref{eq:common} gives $z\le v+3\eta_2$.
Since $u>v$, at least one of the two allocations has a positive exponent.
\end{proof}

\subsection{The relation space}

Let $W_i=U_i^*$ be the space of possible values at decoder $i$.
The row relations among the four demands form
\[
 \cK=\left\{(u_i)_i\in\bigoplus_i U_i:\sum_i u_i=0\right\}.
\]
Put $h=\dim\cK=\sum_i r_i-d$. Write $K_i=\{\lambda\in\cK:\lambda_i=0\}$.
The dual of the $i$th coordinate projection is
$F_i:W_i\to\cK^*$, with $F_i(w)(\lambda)=w(\lambda_i)$.
Put $P_i=\im F_i=K_i^\perp$.
The space of true output tuples is
\begin{equation}\label{eq:D}
 D=\left\{(w_i)_i:\sum_i F_i(w_i)=0\right\}\le\bigoplus_i W_i .
\end{equation}
It has dimension $d$.
Indeed it is the annihilator of $\cK$.
By \eqref{eq:uniform},
\begin{equation}\label{eq:relations}
\begin{aligned}
 k_i\eqdef\dim K_i&=(h-r_i)_+,\\
 \dim\ker F_i&=(r_i-h)_+,\\
 \dim(K_i\cap K_j)&=(h-r_i-r_j)_+\quad(i\ne j).
\end{aligned}
\end{equation}
In particular $F_i$ is injective whenever $k_i>0$.

\begin{lemma}[A conditional entropy inequality]\label{le:cosets}
Let $Y_i$ take values in vector spaces $P_i$ inside a common space, for $i=1,2,3$.
If $Y_1+Y_2+Y_3$ is constant, then
\begin{equation}\label{eq:cosets}
 2H(Y_1,Y_2,Y_3)-\sum_{i=1}^3 H(Y_i)
     \le \dim(P_1\cap P_2\cap P_3).
\end{equation}
The same bound holds conditionally if the sum is known given the conditioning variable.
For blocks, use the corresponding product spaces and normalized entropies.
\end{lemma}
\begin{proof}
Write $Y=Y_3$ and $Q_i=P_i\cap P_3$ for $i=1,2$.
Given $Y_2$, the coset $Y+Q_1$ is fixed, and conversely $Y$ and $Y_1$ determine each other given $Y_2$.
Thus $H(Y_1\mid Y_2)\le H(Y\mid Y+Q_1)$.
The symmetric inequality uses $Y+Q_2$.
The left side of \eqref{eq:cosets} is
$H(Y_1\mid Y_2)+H(Y_2\mid Y_1)-H(Y)$.
By subadditivity of the entropies of the two cosets it is at most
$H(Y\mid Y+Q_1,Y+Q_2)$.
An intersection of the two cosets has size at most $q^{\dim(Q_1\cap Q_2)}$.
Conditioning and taking products give the remaining statements.
\end{proof}

\begin{lemma}[Obstruction in the relation space]\label{le:dual}
For a triple $J$ suppose that $k_j>0$ for $j\in J$ and that $k_j+k_\ell<h$ for every pair in $J$.
Some cut-feasible rate tuple has a positive success exponent.
\end{lemma}
\begin{proof}
Let $i$ be the remaining decoder. Set
\[
\begin{aligned}
 K&=\sum_{j\in J}k_j,&
 c_{j\ell}&=h-k_j-k_\ell,\\
 z&=\dim\bigcap_{j\in J}P_j,&
 u&=\min_{\{j,\ell\}\subset J} c_{j\ell}>0 .
\end{aligned}
\]
For $a\in J\setminus\{j,\ell\}$ we have
$c_{j\ell}=d-r_i-r_a$ and $d-r_i=2h-K\ge2u$.
Moreover $P_j+P_\ell=\cK^*$ by \eqref{eq:relations}, so $\dim(P_j\cap P_\ell)=c_{j\ell}$.

First use a common message $C$ of rate $d-2u$ and a private link of rate $u$ to each decoder in $J$.
Decoder $i$ sees enough by the preceding bound.
A group containing just one member $a$ of $J$ sees $d-u\ge r_i+r_a$, and all others meeting $J$ see $d$ or more.
Condition on $C$, which determines $Z_i$.
The images $F_j(Z_j)$ for $j\in J$ have a known sum, and each $F_j$ is injective.
Their joint conditional entropy is at least $2u-\eta_1$ and each marginal conditional entropy is at most $u$.
By \lemref{le:cosets},
\begin{equation}\label{eq:lowerz}
 z\ge u-2\eta_1.
\end{equation}

Next set $C_0=\sum c_{j\ell}=3h-2K$ and $w=\min(C_0,d-r_i)$.
Use only the three pairs in $J$, with rates bounded by $c_{j\ell}$ and summing to $w$, and a common link of rate $d-w$.
Decoder $i$ receives at least $r_i$. A group meeting $J$ only at $a$ misses at most $c_{j\ell}$, and all other groups meeting $J$ see all $d$ units.

For a pair $j\ell$ let $D_{j\ell}$ be the subspace of $D$ supported on that pair.
By \eqref{eq:D} it is identified with opposite values $(x,-x)$ for $x\in P_j\cap P_\ell$.
Orient the three pairs cyclically.
The kernel of the addition map consists of the same value circulating on the three oriented pairs. Its dimension is $z$.
Consequently $\dim\sum D_{j\ell}=C_0-z$.
A linear form on $D$ is recoverable from the complementary outputs precisely when it annihilates $D_{j\ell}$.
Thus the three groups complementary to the pairs all recover a common space of rank $d-C_0+z$.
Only the common link reaches all three groups.
Applying \lemref{le:common} yields $z\le C_0-w+3\eta_2=(h-K)_++3\eta_2$.
Since $u-(h-K)_+=\min(u,\min_{j\in J}k_j)>0$, this is incompatible with \eqref{eq:lowerz} as both losses tend to zero.
\end{proof}

\section{Reduction to the complementary case}\label{s:dimension}

\subsection{Achievability in the four dimension ranges}\label{s:generic}

Two configurations are equivalent if an invertible change of source coordinates takes the four labeled subspaces of one to those of the other. Output bases can always be changed at the decoders.

\begin{lemma}[One orbit]\label{le:generic}
Under \eqref{eq:uniform} and $r\in\cS_d$, the marginal dimensions and $d$ determine the configuration up to equivalence. The same assertion holds after any common integer scaling and extension of the field.
\end{lemma}
\begin{proof}
For two subspaces, extend a basis of their intersection.
For three subspaces $A,B,C$ with $A\cap B=0$, first separate $C\cap A$ and $C\cap B$ inside $C\cap(A+B)$.
The remaining part is a graph between subspaces of $A/(C\cap A)$ and $B/(C\cap B)$, since both projections of the quotient are injective.
Choose matching bases for the graph, then extend them to bases of $A$ and $B$.
Complete a basis of $C\cap(A+B)$ to one of $C$ outside $A+B$.
The sizes of all these lists are fixed by the joint ranks.

In cases (i) and (ii) of \eqref{eq:simple}, remove any full spaces.
There are at most two spaces left, or three with a disjoint pair.
In cases (iii) and (iv), $P_1=\cK^*$ by \eqref{eq:relations}.
In (iii) we also have $P_2=\cK^*$.
In (iv), $r_1+r_2\ge d$ gives $h\ge r_3+r_4$, so $P_3\cap P_4=0$.
The dimensions of the $P_j$ and of their pair sums follow from \eqref{eq:relations}.
The annihilator of any triple sum is zero since no nonzero relation is supported on one decoder.
Thus the same basis argument determines the $P_j$.
The maps $F_j$ onto these spaces are determined up to domain bases since their nullities are fixed.
Equation~\eqref{eq:D} recovers the joint output subspace.
This recovers the configuration by taking the duals of the coordinate projections.
All arguments are unchanged by common scaling and field extension.
\end{proof}

\begin{lemma}[Small fields suffice]\label{le:fourfield}
Suppose \eqref{eq:uniform} holds and $r\in\cS_d$.
Over a field of size at least four, every integer cut-feasible allocation is attained by a one-sample linear code.
\end{lemma}
\begin{proof}
We give a reduced list of groups at which it suffices to attain \eqref{eq:uniform}.
A group attaining its sum of marginal dimensions certifies independence for all its subsets. A group attaining rank $d$ certifies full rank for all its supersets.
These rules give the following lists in nonincreasing order of the prescribed $r_i$.
\begin{itemize}
\item In (i) test $1,2,34$, and add the singletons $3,4$ if $r_3+r_4>d$. If $r_3=d$ one can instead test just the four singletons.
\item In (ii) with $r_2<d$, test $1,23,24,34$ and add $2$ if $r_2+r_3\ge d$, or $234$ otherwise.
\item In (iii) test $134,234$. If $r_1+r_2\ge d$ add $12$. Otherwise add $123,124$, and also $12$ if $r_1+r_2+r_3\ge d$, or $1234$ otherwise.
\item In (iv) with $r_1<d$, test $234,12,13,14$ and add $1$ if $r_1+r_3\ge d$, or $134$ otherwise.
\end{itemize}
Each list has at most five groups, at most four of target rank $d$, and at most four containing any one decoder.

Let $a$ be the total number of symbol positions. First construct $r_i$ output rows for decoder $i$ in the formal space $\F_q^a$, supported on positions it can read.
For a tested group $I$ make a bipartite graph with $r_i$ copies of each $i\in I$ and with the available positions.
A subset of copies supported on $J\subseteq I$ has deficiency at most
$\sum_{j\in J} r_j-L_J\le(\sum_{i\in I}r_i-d)_+$.
By Hall's theorem~\cite{Hall} there is a matching of size $\min(d,\sum_{i\in I}r_i)$.
It witnesses a nonzero minor polynomial of that order in the formal rows.

Fix one such minor per test. Specialize the rows one at a time while keeping all minors nonzero as polynomials in the remaining rows.
When a minor uses the current row, the choices that make it identically zero form a proper linear subspace, by linearity in that row.
At most four such subspaces must be avoided.
A vector space over a field of size $Q$ cannot be covered by $Q$ proper subspaces, by counting and their common zero.
Thus the specialization is possible.

Next project the formal position space to dimension $d$, preserving the spans of the selected independent rows of each test.
While the current dimension $a'>d$, quotient by a line avoiding all these spans.
Each has codimension at least one and at most four of them can have codimension one. Their union occupies at most the fraction
\[
 Q^{-1}+3(Q^{-1}-Q^{-2})+Q^{-2}<1,\qquad Q=q\ge4.
\]
Indeed enlarge at most four sets to hyperplanes, each additional one meeting the first in codimension at most two, and allow a fifth space of codimension at least two.
The projected unit vectors are the encoding rows.
The output rows have all the prescribed ranks, so \lemref{le:generic} gives the actual demands by changing bases.
\end{proof}

Scalar demands admit a direct argument over every field.

\begin{lemma}[Scalar marginals]\label{le:scalar}
If $r_1=1$, \eqref{eq:uniform} holds and $r\in\cS_d$, then every feasible budget with $DR$ integral is achieved at length $D$ over $\F_q$.
\end{lemma}
\begin{proof}
Drop zero demands, restrict links to the remaining decoders and combine identical links. Let $k$ be the number of remaining decoders.
The possibilities are $d=k$, $d=1$, or $d=k-1$. Indeed the only other possibility, $k=4,d=2$, lies outside \eqref{eq:simple}.
The independent case $d=k$ follows by matching $D$ copies of each decoder to distinct positions.

When $d=1$, select $D$ positions read by each decoder.
We claim that the columns of a $D$-by-$a$ matrix can be chosen so each selected set is a basis, where $a$ is the number of positions.
Induct on $a$, with dimensions zero and $a$ immediate.
If each column occurs in at most two sets, specialize the determinant polynomials column by column as in \lemref{le:fourfield}, since $q\ge2$.
Otherwise one column occurs in at least three of the at most four sets.
Choose another column so the two together meet every set.
In the complementary sets of size $a-D$ the two columns never occur together.
Identify them, use induction on $a-1$ columns with dimension $a-D$, and duplicate the identified column.
Take a generator of the orthogonal row space.
Its original sets are bases, because a vector in that row space vanishing on a selected set would be supported on an independent complementary set and hence zero.

For $d=k-1$, rescale so the sole relation is that the $k$ outputs sum to zero.
Let $a$ again count positions and put $l=(kD-a)_+\le D$.
For $a\ge kD$ use matching as in the independent case.
Otherwise let $H\le(\F_q^D)^k$ impose the zero-sum relation on the first $l$ coordinates only. This space has dimension $a$ and contains every true output tuple.
For each symbol position choose a column in $H$ supported on its readers.
We claim the $a$ columns can be chosen to form a basis.

For a subfamily of positions join readers of each position into a clique and consider the connected components of the participating vertices.
Within a component $C$ the allowed columns span dimension $D|C|-l$. The last $D-l$ coordinates are free at every vertex and differences along a spanning tree generate the first $l$ zero-sum coordinates.
The number of chosen positions inside $C$ is at most
$a-D(k-|C|)=D|C|-l$
by the cut for its complement.
Summing over components gives the independent transversal condition of Rado~\cite{Rado}.
Send the coordinates of the true output in the resulting basis. Each decoder needs only the symbols whose columns meet that decoder.
\end{proof}

For $m=\max_i r_i\ge2$, apply \lemref{le:fourfield} to $D$ copies over $\F_{q^m}$. This field has at least four elements.
Expanding a code over that field into $\F_q$ coordinates gives exactly $mD$ samples.
In fact the same argument works at length $aD$ whenever $q^a\ge4$.
Together with \lemref{le:scalar} this proves the asserted blocklength in all four ranges.

\subsection{Two residual patterns}

Assume that \eqref{eq:uniform} holds, $r\notin\cS_d$, and neither \lemref{le:primal} nor \lemref{le:dual} applies.
In particular $r_1<d$, since otherwise the last three decoders give the first obstruction.
Failure of (iii) gives $k_2,k_3,k_4>0$.
By \lemref{le:dual}, $k_3+k_4\ge h$, whence $r_1+r_2\ge d$.
Failure of (iv) gives $k_1>0$ as well.
Now $r_i=h-k_i$ and $k_1\le k_2\le k_3\le k_4$.
Applying \lemref{le:dual} to $123$ and \lemref{le:primal} to $1,2,3$ gives $k_2+k_3\ge h,\quad k_1+k_4\le h$.
If $k_3+k_4=h$, then $k_2=k_3=k_4=h/2$.
If $k_3+k_4>h$, then $r_1+r_2>d$.
In this case $k_1+k_2<h$ would give $r_3+r_4<d$ and the three groups $1,2,34$ would have pair sums $r_1+r_2,d+k_2,d+k_1$, all strictly larger than $d$.
Thus $k_1+k_2\ge h$, forcing $k_2=k_3=k_4=h-k_1$.

In both cases put $m=r_2=r_3=r_4$, $g=r_1-m$ and $t=m-g$.
The two resulting patterns are
\begin{equation}\label{eq:AB}
 (r_1,r_2,r_3,r_4)=(2g+t,m,m,m),\qquad
 \begin{cases}
 \mathrm{A}:&d=3g+2t,\\
 \mathrm{B}:&d=2g+2t .
 \end{cases}
\end{equation}
In A, $t=k_1>0$. In B, $t=d-r_1>0$.
When $g=0$, \eqref{eq:uniform} gives pairwise complementarity.
We next exclude $g>0$ by testing two rate tuples against the same subspace invariant in each pattern.

\subsection{Two incompatible allocations in pattern A}

The space at decoder 1, the center, is complementary to each of the three other spaces. We call decoders 2, 3 and 4 the leaves.
The leaves are pairwise disjoint and together span $V$.
Define
\[
 C=U_1\cap (U_2+U_3)\cap (U_2+U_4),\qquad
 z=\dim(C\cap(U_3+U_4)).
\]
Projection along $U_2$ onto $U_1$ sends $U_3,U_4$ to $m$-dimensional spaces whose sum is $U_1$.
Their intersection is $C$, of dimension $2m-r_1=t$.

\paragraph{First allocation.}
Give decoder 1 private rate $2g$ and each leaf private rate $g$.
Give links $134$ and $234$ rate $t$ each, carrying $A$ and $B$ respectively.
Unlisted links have rate zero throughout.
Decoders 1 and 2 are tight, each center--leaf pair reads $d$ units, each pair of leaves reads $2m$, and each triple reads at least $d$.

Write $\eta$ for the success loss of this code.
Tightness gives $f_A(U_1),f_B(U_2)\ge t$ and $H(B\mid Z_2)\le\eta$.
For $j=3,4$, the private link and $B$ suffice in addition to $A$, so
\[
\begin{aligned}
 H(Z_j\mid A,Z_2)&\le g+\eta,\\
 f_A(U_2+U_j)&\ge 2m-(m+g+\eta)=t-\eta .
\end{aligned}
\]
Intersect these two sums with $U_1$.
Supermodularity and $f_A(V)\le t+\eta$ imply $f_A(C)\ge t-4\eta$, hence $H(A\mid Z_C)\le5\eta$.
It follows in turn that
\[
 H(Z_j\mid B,Z_C)\le g+5\eta,\qquad f_B(C+U_j)\ge t-5\eta ,
\]
since $C\cap U_j=0$.
Applying supermodularity to $U_2,C+U_3,C+U_4$ yields
\[
\begin{gathered}
 C'=U_2\cap(C+U_3)\cap(C+U_4),\\
 \dim C'\ge f_B(C')\ge t-12\eta.
\end{gathered}
\]
Each $u\in C'$ has unique decompositions $u=c_3+v_3=c_4+v_4$ with $c_j\in C$ and $v_j\in U_j$.
The map $u\mapsto c_3-c_4=v_4-v_3$ is injective since $U_3\cap U_4=C\cap U_2=0$.
Therefore $z\ge t-12\eta$.

\paragraph{Second allocation.}
Let $w=\min(3g,2g+t)$.
Split $w$ among the three $1j$ links with each at most $g$.
Set $R_{234}=m$ and $R_{\all}=2g+t-w$.
The total is $d$. Decoder 1 sees $r_1$, each leaf sees at least $m$, and any two leaves miss at most $g=d-2m$.
Every center--leaf pair and every triple can read all $d$ units.
The groups $1,23,24,34$ share a function of rank $z$, but only the common link meets all four.
By \eqref{eq:common}, $z\le (t-g)_++4\eta'$ for the new success loss $\eta'$.
Combining the two bounds gives $12\eta+4\eta'\ge\min(g,t)>0$.

\subsection{Two incompatible allocations in pattern B}

Here the leaves are pairwise complementary.
Put $C_j=U_1\cap U_j$ for $j=2,3,4$.
These spaces have dimension $g$ and are pairwise disjoint.
Write $z=\dim(C_4\cap(C_2+C_3))$, so their sum has dimension $3g-z$.

\paragraph{First allocation.}
Give all four private links rate $t$, and links $124,134$ rate $g$ each, with messages $A,B$.
Every pair reads at least $2t+2g=d$ and decoders 1, 2, 3 are tight.
By \eqref{eq:sat}, $H(A\mid Z_{C_2}),H(B\mid Z_{C_3})\le2\eta$.
Since $U_4\cap(C_2+C_3)=C_4\cap(C_2+C_3)$,
\[
 m-z-\eta\le H(Z_4\mid Z_{C_2+C_3})\le t+4\eta.
\]
Thus $z\ge g-5\eta$.

\paragraph{Second allocation.}
Split $w=\min(3g,2g+t)$ among the links $1j$ with rates $a_j\le g$.
Use private rates $r_1-w$ at decoder 1 and $m-a_j$ at each leaf $j$.
All decoders are tight. Two leaves read $2m$ and a center--leaf pair reads $2m+g-a_j\ge d$.
By \eqref{eq:sat}, conditional on $Z_{C_2+C_3+C_4}$ the three pair messages have total entropy at most $6\eta'$.
Consequently
\[
\begin{gathered}
 r_1-\eta'\le H(Z_1)\le r_1-w+3g-z+6\eta',\\
 z\le (g-t)_++7\eta'.
\end{gathered}
\]
We obtain $5\eta+7\eta'\ge\min(g,t)>0$.

In each comparison the two rate tuples are fixed.
Taking the optimal codes and passing to the limit preserves the displayed inequalities between the two losses.
This proves the exponential separation in both interiors of \eqref{eq:AB}.

\section{An Integral Decomposition of the Cut Constraints}\label{s:decomp}

We now turn to the complementary case.
In $D$ copies each decoder wants $mD$ symbols over $\F_q$, and every pair wants $2mD$.
Put $a=mD$ and count each unit of $DR_S$ as one slot on $S$.
Write $L_i,L_{ij}$ for read counts in this integral problem.
The constraints are
\begin{equation}\label{eq:normal}
 L_i\ge a,\qquad L_{ij}\ge 2a\quad(i\ne j).
\end{equation}
A slot may be reassigned to a smaller set of readers, since the other readers can ignore it. An empty slot can be discarded. Call a feasible assignment minimal under deletion if no one reader can be deleted from any slot while retaining \eqref{eq:normal}.
A greedy deletion process terminates, since each step reduces the total number of incidences.

\begin{lemma}[Integral decomposition]\label{le:patterns}
Every integer allocation satisfying \eqref{eq:normal} contains, after deleting readers and unused slots, a disjoint union of the patterns in Table~\ref{tab:five}, up to permutations of decoder labels. The sum of their parameters $t$ is $a$.
\end{lemma}

\begin{table}[!t]
\centering
\caption{Integral patterns. Each occurrence is one slot. $K_4$ denotes all six pairs. A star centered at $i$ has one slot on each pair containing $i$.}
\label{tab:five}
\begin{tabular}{@{}ccl@{}}
\toprule
Pattern & $t$ & Slot multiset\\
\midrule
I & 1 & $134,234$\\
II & 2 & $123,1,24,34,23$\\
III & 2 & $123,1,24,34,2,3$\\
IV & 3 & $123$ and $K_4$\\
V & 3 & $123,123,14,24,34,1,2,3$\\
\midrule
VI & 1 & $13,23,4$\\
VII & 2 & $K_4$ except $12$\\
VIII & 3 & $13,14,23,24$ twice each\\
IX & $1+|J|$ & \begin{tabular}[t]{@{}l@{}}One star per $i\in J\subseteq[4]$,\\one private slot per $i\notin J$\end{tabular}\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
After every subtraction minimize again if necessary, stopping at $a=0$.
Write $e_i=L_i-a$ for the nonnegative singleton slacks.
A positive slot $S$ requires, for each $i\in S$, an active cut $I$ with $I\cap S=\{i\}$.
These are the only cuts that would lose a unit.
Two decoders with zero singleton slack cannot share a slot.
In particular no slot reaches all four.

\paragraph{At least two distinct triples.}
If two triples have both common readers of positive slack, subtract I.
This uses one slot of each triple and reduces $a$ by one.
Each pair reads both slots and the only singleton slacks consumed are one at each common reader.

Otherwise two distinct triples share a zero-slack reader, say 1.
All other readers have positive slack since they each share a slot with 1.
Every triple must contain 1, since one missing it would permit I.
Write $z_i$ for the number of triples missing leaf $i\in\{2,3,4\}$ and $z=\sum_i z_i$.
All three leaf pair cuts are active. Indeed a triple missing $i$ needs the active pair $ij$ for each other leaf $j$ on it, and at least two $z_i$ are positive.
Let $x_i$ count slots on $1i$ and $y_{ij}$ those on the leaf pair $ij$.
Using $e_1=0$ and the active leaf pairs gives
\[
 x_i\le e_i-z+z_i,\qquad
 y_{ij}=e_i+e_j-z_k\ge z ,
\]
where $i,j,k$ are the three leaves.
With $E=e_2+e_3+e_4$, the private rate at leaf $i$ is $a-E-x_i\ge0$.
The private count at 1 is at least $a-z-\sum_i(e_i-z+z_i)=a-E+z\ge z$.
Subtract II, using any positive triple, a private slot at 1 and all three leaf pairs.
This consumes one unit of singleton slack at the two included leaves and no pair slack.

\paragraph{One distinct triple.}
Let $123$ occur $z>0$ times.
Write $v=e_4$, let $x_i$ count $i4$, $p_i$ count private slots, and $y_{ij}$ count pairs internal to $123$.
For $i,j\in\{1,2,3\}$,
\begin{equation}\label{eq:edge}
 y_{ij}+z\le e_i+e_j,\qquad x_i\le e_i+v ,
\end{equation}
with equality in the second inequality if $e_i>0$, by minimality of the triple.
At most one $e_i$ in $123$ is zero. Since $\sum_{i=1}^3 x_i\le a+v$, it follows that $\sum_{i=1}^3 e_i\le a-v$.

If $e_1=0$ after relabeling, then $e_2,e_3\ge z$ and $p_1=a-x_1-z-y_{12}-y_{13}\ge z$
by \eqref{eq:edge} and $x_1\le v$.
If $y_{23}>0$, subtract II.
If $y_{23}=0$, then $p_2\ge e_3$ and $p_3\ge e_2$.
Indeed,
\[
 p_2=a+e_2-x_2-z-y_{12}
 \ge a-v-e_1-e_2\ge e_3 ,
\]
and the other estimate is symmetric.
Subtract III. Its only pair slack requirement is one on $23$, available since $e_2+e_3-z\ge z$.

Suppose instead all $e_1,e_2,e_3$ are positive.
If all three $y_{ij}$ are positive, subtract IV.
Otherwise assume $y_{23}=0$.
The preceding estimates still give $p_2,p_3\ge1$.
A positive $y_{13}$ or $y_{12}$ permits II with private slot at 2 or 3, respectively.
If all the $y_{ij}$ vanish, all three $p_i$ are positive.
For $z\ge2$ subtract V. For $z=1$ subtract III, since $e_2+e_3-z\ge1$.
All subtractions used here have the specified slots. In II and III the two leaves on the pairs to 4 each use one unit of singleton slack. In IV and V all three leaves do so. The other cuts need no slack beyond the one specified for III.
The bounds on the $e_i$ also ensure $a\ge t$ in each step.

\paragraph{Only singleton and pair slots.}
For each pair let $d_{ij}=e_i+e_j-R_{ij}$ be its slack, where $R_{ij}$ now counts slots.
Set $w=a-\sum_i e_i$.
Counting the incident slots at $i$ gives
\begin{equation}\label{eq:low}
 p_i=w-e_i+\sum_{j\ne i} d_{ij}.
\end{equation}
Each $i$ with $e_i>0$ has at least two tight incident pairs.
There must be one by minimality, and its pair rate is positive.
Deleting $i$ from this very pair then requires another tight incident pair.
Thus at most one $d_{ij}$ at such $i$ can be positive.

If $w<0$, every vertex must have a positive incident pair slack by \eqref{eq:low}.
A vertex of zero singleton slack is impossible. Its slack pair would lead to a positive-slack neighbor $j$ with $d_{ij}\le e_j$ and $p_j<0$.
So the positive pair slacks form a perfect matching, say $12,34$.
For either matched edge, $d_{ij}\ge\max(e_i,e_j)-w$ and $d_{ij}\le e_i+e_j$.
All $e_i$ are therefore at least $-w$ and the matching slacks are at least $-2w$.
Subtract VIII, which uses two copies of each unmatched pair, one unit of every singleton slack and two units of each matched pair slack. Here $a\ge-3w\ge3$.

Now let $w\ge0$ and suppose $d_{ij}>0$, with $e_i>0$.
If $e_j>0$ and $R_{ij}>0$, subtract VII with the missing pair opposite $ij$.
Both $i,j$ have two other tight incident pairs and these are all positive.
The subtraction uses one unit of $e_i,e_j,d_{ij}$.
Otherwise $p_j\ge1$ by \eqref{eq:low}, since either $e_j=0$ or $d_{ij}=e_i+e_j$.
Subtract VI centered at $i$ with the private slot at $j$.
It consumes one unit of $e_i$ and $d_{ij}$.
In both cases $a\ge\sum e_i\ge t$.

If all pair slacks vanish, $p_i=w-e_i$ and $R_{ij}=e_i+e_j$.
For $l=1,\ldots,w$ use IX with $J=\{i:e_i\ge l\}$.
These stars and private slots use the allocation exactly, with total parameter $w+\sum_i e_i=a$.
Every earlier step decreased $a$ by its positive parameter, completing the induction.
\end{proof}

\section{Codes at the Prescribed Blocklength}\label{s:construction}

Assume that \eqref{eq:graph} holds, $b=sm$, and $3k(A)\le b$.
We give an exact realization of each row of Table~\ref{tab:five}.
For a pattern of parameter $t$, encode $t$ copies of the original source.
One slot carries $m$ original symbols or, equivalently, $b$ prime-field symbols. Expand the linear forms using the trace pairing and a prime-field basis. In the chosen ordering write $M$ for the resulting graph operator on $V_0=\F_p^b$, and use the same letter for its $t$-fold repetition on $V_0^t$.
Write $U_i(E)$ for the part of $U_i$ parameterized by $v\in E$ in \eqref{eq:graph}.
Sending a row space means sending evaluations on a basis.

The sum of the $t$'s is $mD$ by \lemref{le:patterns}.
Each available slot represents one unit of $DR_S$ and hence exactly $m$ symbols at length $mD$. The slot sizes in this construction therefore give the desired blocklength without a further extension of the coding field.

\subsection{Two elementary matrix facts}

\begin{lemma}[Splitting subspaces]\label{le:split}
If an operator $B$ on a space of dimension $tb$ has all its geometric multiplicities at most $b$, there exists a $b$-dimensional $H$ over the original field such that $V=H\oplus BH\oplus\cdots\oplus B^{t-1}H$.
\end{lemma}
\begin{proof}
This is the sufficient direction of the splitting criterion in~\cite[Cor.~2.4--2.5]{AR}.
Here is a short proof. In rational canonical form the number of nonconstant invariant factors equals the largest geometric multiplicity. Indeed, a root of the smallest nonconstant factor occurs in every larger factor in the divisibility chain, and a cyclic block has one eigenvector direction per distinct root.
Thus a basis consists of at most $b$ lists
$x_j,Bx_j,\ldots,B^{l_j-1}x_j$.
Pad by empty lists with $x_j=0$.

If two lengths are $a,c$ with $a\ge c+2$, shorten the first list by one and lengthen the second by one, replacing its generator $y$ by $y+\lambda B^{a-c-1}x$, where $x$ generates the first.
The first $c$ new vectors differ from the old ones by retained vectors of the first list.
The new last vector is $B^cy+\lambda B^{a-1}x$.
At most one value of $\lambda$ puts it in the span of the retained vectors. This works even over $\F_2$.
Repeat until the lengths all equal $t$ and take $H$ spanned by the generators.
\end{proof}

\begin{lemma}[An invertible commutator]\label{le:comm}
Suppose $M,M-\id$ are invertible on $\F_p^b$ and the largest geometric multiplicity is at most $b/2$.
There is a linear map $C$ on $\F_p^b$ with $MC-CM$ invertible.
\end{lemma}
\begin{proof}
For general results on ranks of commutators see~\cite{GL}. Here a direct count suffices. Choose $C$ uniformly among all matrices.
For a non-eigenvector $x$, $Cx$ and $CMx$ are independent and uniform, giving probability $p^{-b}$ of $MCx=CMx$.
For an eigenvector at a base-field root of multiplicity $k_\lambda$ in the geometric sense, the probability is $p^{k_\lambda-b}$.
Count one vector per projective line. There are at most $p-2$ base-field eigenvalues and $2k_\lambda\le b$.
The probability of any failure is at most
\[
 \frac{1-p^{-b}}{p-1}
 +\sum_\lambda\frac{p^{k_\lambda}-1}{p-1}\,p^{k_\lambda-b}
 \ \le\ \frac{1-p^{-b}+p-2}{p-1}<1 .
\]
\end{proof}

\subsection{Patterns with only singleton and pair slots}

\paragraph{VI and VII}
In VI send $U_1,U_2,U_4$ on $13,23,4$ respectively.
In VII use two samples. Give $13,23$ the first-sample answers of decoders 1 and 2, and $14,24$ their second-sample answers.
Decoder 3 now knows sample one and decoder 4 knows sample two.
Send the sum of decoder 3's second answer and decoder 4's first answer on $34$.

\paragraph{VIII}
Use three samples with parameter space $W=V_0^3$.
Let $E_1,E_2,E_3$ be its three coordinate copies of $V_0$, and let $E_4$ be the diagonal copy.
Every three form a direct sum and all are invariant under $M$.
In $W\oplus W$ define $B_i$ by the respective conditions
\[
 y\in E_1,\quad x\in E_2,\quad y-x\in E_3,\quad y-Mx\in E_4 .
\]
Each $B_i$ has dimension $4b$ and contains $U_i$.
Any pair of the four left sides determines $(x,y)$, so $\dim(B_i\cap B_j)=2b$.
Every triple intersection is zero. Indeed the three corresponding left sides obey one relation with invertible coefficients drawn up to signs from $\id,M,M-\id$. These preserve the respective $E_i$ and the three $E_i$ are independent.
On each available pair send $B_i\cap B_j$ using its two slots.
Each decoder sees two disjoint spaces of dimension $2b$ spanning its $B_i$.

\paragraph{IX}
Index the $1+|J|$ samples by $0$ and the centers $i\in J$.
For the star at $i$ choose coordinates separately within every sample, in the same way, so that $i$ is the horizontal axis and the other three spaces are vertical, diagonal and the graph of $M_i$.
This is a relabeling of \eqref{eq:graph}.
Choose $C_i$ as in \lemref{le:comm}, and let $E$ be supported on samples $i,0$ with parameter $v$ on $i$ and $C_i v$ on 0.
In these two samples $E\oplus M_i^{-1}E=V_0\oplus V_0$,
since membership in the intersection requires $(M_i C_i-C_iM_i)v=0$.
From the star send to its three neighbors their own vertical, diagonal and graph directions parameterized by $E,E,M_i^{-1}E$, respectively.

The center subtracts vertical directions from the other two messages, recovering both of its answers on samples $i,0$.
Each neighbor gets a part of its own demand supported on $i,0$ whose projection to sample $i$ is invertible.
Every noncenter additionally receives its sample 0 answer privately.
All decoders therefore know their own answer at 0 and can remove it from every incoming contribution. The empty $J$ gives just the private links.

\subsection{Patterns with triples}\label{s:five}

\paragraph{I}
Send $U_1$ and $U_2$ on $134$ and $234$.
The other decoders obtain the full source.

\paragraph{II and III}
Choose $V_0^2=H\oplus MH$ by \lemref{le:split}, since the repeated geometric multiplicities are at most $2b/3$.
Put $J'=(M-\id)^{-1}H$. Then $H\cap J'=0$.
Use the following slots.
\[
\begin{array}{c|cccc}
 \text{link}&123&1&24&34\\ \hline
 \text{space}&U_1(H)&U_1(J')&U_4(H)&U_4(J')
\end{array}
\]
Give $U_2(H)$ to 2 and 3 using $23$ in II and duplicate it on the private links in III.
Decoders 1 and 4 have their answers.
Decoder 2 removes the first coordinate in $U_4(H)$ and obtains $U_2(MH)$.
Decoder 3 removes the coordinate difference in $U_4(J')$ to obtain $U_3(J')$, and also knows $U_3(H)$.

\paragraph{V}
Use \lemref{le:split} to take $W=V_0^3=H\oplus MH\oplus M^2H$.
Send $H\times H$ on the two slots of $123$.
On $14,24,34$ send the respective parts of $U_4$ parameterized by $M^{-1}H,\quad H,\quad (M-\id)^{-1}H$.
They sum directly to $W$, as one sees by applying $M(M-\id)$.
Decoder 4 succeeds. As in II and III, decoders 1, 2, 3 obtain the parts of their own spaces parameterized respectively by
$H+M^{-1}H$, $H+MH$ and $H+(M-\id)^{-1}H$.
Each has dimension $2b$.
The private links complete the desired bases.

\paragraph{IV}
Use the same splitting of $W$ as in V.
For two matrices $U,V$ with $b$ columns write $(U,V)$ for the span of their stacked column pairs.
We need $3b$-by-$b$ matrices $U,V$ and $Z=(M-\id)^{-1}(U-V)$ such that
\begin{equation}\label{eq:uv}
 [U,V,M^{-1}U],\quad [U,V,MV],\quad
 [U,V,Z],\quad [M^{-1}U,V,Z]
\end{equation}
are all nonsingular.
Send the seven spaces in Table~\ref{tab:matrix}.
Decoder 1 obtains $(0,U)$ by subtraction and then the horizontal directions $V,U,M^{-1}U$.
Decoder 2 uses $(V,0)$ to obtain the vertical directions $U,V,MV$.
Decoder 3 subtracts $(V,V)$ from $(V,U)$ to obtain $(0,U-V)$.
Since $MZ-Z=U-V$, it recovers the diagonal directions $U,V,Z$.
The last three slots give decoder 4 the graph directions $M^{-1}U,V,Z$.
These are exactly the tests in \eqref{eq:uv}.

\begin{table}[!t]
\centering
\caption{Pattern IV uses seven slots, each of $b$ prime-field symbols.}
\label{tab:matrix}
\begin{tabular}{@{}cc@{\qquad}cc@{}}
\toprule
Link & Space & Link & Space\\
\midrule
$123$ & $(V,U)$ & $14$ & $(M^{-1}U,U)$\\
$12$ & $(V,0)$ & $24$ & $(V,MV)$\\
$13$ & $(U,U)$ & $34$ & $(Z,MZ)$\\
$23$ & $(V,V)$ & &\\
\bottomrule
\end{tabular}
\end{table}

It remains to make this simultaneous choice over the original prime field.
Let $U$ be a basis matrix of $H$, and set
\[
 V=U+MUR,\qquad Z=-(M-\id)^{-1}MUR
\]
for a nonsingular $b$-by-$b$ matrix $R$ to be chosen.
The first two tests follow from the splitting, and the third from
$(M-\id)^{-1}MH\cap(H+MH)=0$.
Indeed, if $(M-\id)(x+My)\in MH$ for $x,y\in H$, comparison of the $H$ and $M^2H$ components gives $x=y=0$.

For the fourth test, set $L=M^{-1}H+(M-\id)^{-1}MH$.
The sum is direct and complementary to $H$.
Applying $M(M-\id)$ gives $(M-\id)H,M^2H,(M^2-M)H$ for these three summands, which form a direct sum.
Let $\pi$ be the projection modulo $L$ and $B=(\pi U)^{-1}\pi MU$.
The last test amounts to invertibility of $\id+BR$.
If $B$ is singular, there exists a nilpotent matrix $N$ with the same image as $B$.
Use one chain of length $\rank B+1$ with image $\im B$, and zero on the remaining coordinates.
There is an invertible $R$ with $BR=N$ by choosing bases of the two kernels and lifts of a common image basis.
If $B$ is invertible, choose $BR$ to be invertible with no eigenvalue $-1$.
This is possible even over $\F_2$ since $b\ge3$, for example by multiplication by an element of degree $b$.
Thus all four tests hold without an extension in the number of samples.

\section{A Graph Criterion for Arbitrary Codes}\label{s:star}

For the converse we use pattern V alone.
Reorder the four spaces with decoder 4 first in \eqref{eq:graph}.
After a change of output coordinates and restriction to the prime field, the demands at decoders $4,1,2,3$, respectively, become
\begin{equation}\label{eq:star}
 X,\qquad Y,\qquad Y+X,\qquad Y+TX .
\end{equation}
Here $X,Y$ are independent uniform vectors in $\F_p^b$ and $T$ is an inverse transpose of the reordered graph operator in suitable bases, so $k(T)=k(A)$.
Denote by $R_*$ the rate vector in prime-field units
\begin{equation}\label{eq:starbudget}
 R_{i4}=R_i=b/3\quad(i=1,2,3),\quad R_{123}=2b/3,
\end{equation}
with other entries zero.
Each pair cut is tight. The center reads $b$ and each leaf reads $4b/3$ (Fig.~\ref{fig:star}).

\begin{figure}[tbp]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\setlength{\fboxsep}{2.7pt}
\setlength{\fboxrule}{0.85pt}
\newcommand{\msg}[4]{\put(#1,#2){\makebox(0,0){%
  \fcolorbox{ink}{white}{\makebox[42pt]{\small $R_{#3}=#4$}}}}}
\newcommand{\decoder}[4]{\put(#1,#2){\circle{20}}%
  \put(#1,#2){\makebox(0,0){\bfseries\small #3}}%
  \put(#1,#2){\makebox(0,0)[l]{\hspace{14pt}\small $#4$}}}
\resizebox{0.99\columnwidth}{!}{\begin{picture}(384,153)
\color{ink}\linethickness{0.7pt}
\put(72,119){\line(1,0){240}}
\put(72,97){\line(0,1){22}}
\put(192,97){\line(0,1){42}}
\put(312,97){\line(0,1){22}}
\put(28,87){\line(1,0){34}}
\put(148,87){\line(1,0){34}}
\put(268,87){\line(1,0){34}}
\put(72,77){\line(2,-1){111}}
\put(192,77){\line(0,-1){50}}
\put(312,77){\line(-2,-1){111}}
\msg{192}{139}{123}{2}
\msg{28}{87}{1}{1}\msg{148}{87}{2}{1}\msg{268}{87}{3}{1}
\msg{126}{50}{14}{1}\msg{192}{50}{24}{1}\msg{258}{50}{34}{1}
\decoder{72}{87}{1}{Y}\decoder{192}{87}{2}{Y+X}
\decoder{312}{87}{3}{Y+TX}\decoder{192}{17}{4}{X}
\end{picture}}
\endgroup
\caption{The seven descriptions of pattern V, in units of $b/3$.
Each rectangle is a message from the single encoder. Lines join it to the decoders that read it. Each pair of decoders collectively reads six units.}
\label{fig:star}
\end{figure}

\subsection{A graph of missing descriptions}\label{s:weighted}

The incidence behind Fig.~\ref{fig:star} extends to any number of leaves.
Let $\Gamma$ be a finite simple graph with vertex set $\mathcal V$ and edge set $\mathcal E$ of size $K\ge1$.
Add a center demanding $X$. Vertex $i$ demands
$B_i=Y+T_i X$, where $X,Y$ are independent uniform on $V_0=\F_p^b$.
For each edge $e=ij$ fix an orientation and suppose $T_i-T_j$ is invertible.
Write $S_e=(T_i-T_j)^{-1}$.
Nonadjacent vertices may even have the same demand.
There are three kinds of descriptions.
\begin{itemize}
\item $A_e$ has rate $u_e$ and is read by the center and by every vertex except $i,j$.
\item $F$ has rate $b-h$ and is read by all vertices and not by the center.
\item Each vertex has a private description of rate $h$.
\end{itemize}
Thus an edge records precisely which vertices \emph{miss} a description.
If two descriptions have the same readers we keep their alphabets separate.
We consider the face of nonnegative rates given by
\begin{equation}\label{eq:face}
 \sum_{e\in\mathcal E}u_e=b,\qquad \max_e u_e\le h\le b.
\end{equation}
All ordinary cuts hold. A vertex has at least $b$ units, a pair of vertices misses at most one edge description, and a pair containing the center sees at least $2b$ units.
The cuts for the center and each pair containing it are equalities. Conversely these equalities force a common private rate $h$ and the displayed sum constraint, while the cut for the two ends of $e$ gives $u_e\le h$.
A triangle with $T_1=0,T_2=\id,T_3=T$ and $u_e=h=b/3$ is exactly \eqref{eq:starbudget}.

For $J\subseteq\mathcal E$ and $D\le\F_p^J$, define
\begin{equation}\label{eq:Wgraph}
\begin{aligned}
 W(D)&=\sum_{z\in D}\im\Big(\sum_{e\in J}z_e S_e\Big),\\
 f_h(J)&=\min_{D\le\F_p^J}
 \big\{\dim W(D)+h(|J|-\dim D)\big\}.
\end{aligned}
\end{equation}
Changing orientations just changes signs of coordinates of $D$.
Write $u(J)=\sum_{e\in J}u_e$ and $\Delta=\max_{J}\{u(J)-f_h(J)\}$.
Use $E_\Gamma$ for the optimal success exponent of this network in base $p$.

\begin{theorem}[Graph criterion]\label{th:graph}
Under \eqref{eq:face} the rate tuple lies in the zero-error closure if and only if
\begin{equation}\label{eq:graphcriterion}
 u(J)\le f_h(J)\qquad(J\subseteq\mathcal E).
\end{equation}
At rational rates satisfying the test there is a finite zero-error linear code over $\F_p$.
If the test fails, every code has exponentially small success probability.
More precisely, $E_\Gamma\le\Delta$. If some $u_e=h$, then for every $J,D$ in \eqref{eq:Wgraph},
\begin{equation}\label{eq:graphlower}
 E_\Gamma\ge
 \frac{\big[u(J)-\dim W(D)-h l\big]_+}
 {1+|J|(8t+2)+\sum_{j=1}^{l}(12L_j-7)} .
\end{equation}
Here $t$ is the size of any vertex cover, $l=|J|-\dim D$, and $L_j$ is the sum of the absolute values in row $j$ of any integer lift of a surjective matrix $\F_p^J\to\F_p^l$ with kernel $D$.
\end{theorem}

For fixed $h$, $f_h$ is a polymatroid rank function.
It vanishes at the empty set. Intersecting a candidate $D$ with a coordinate hyperplane lowers its dimension by at most one, proving monotonicity under addition of an edge.
For two sets extend their minimizers by zeros, and use their sum and intersection for the union and intersection of the edge sets.
The two image spaces add under sums, and the image space of the intersection lies in their intersection.
This gives submodularity.
The operators need not commute. Indeed any list of invertible maps $S_e$ can be realized by a matching of disjoint edges.

\begin{example}[An obstruction requiring every edge]\label{ex:all}
Take a star graph with $K\ge3$ edges, so together with the separate decoder for $X$ there are $K+2$ decoders.
Identify $V_0$ with $\F_{p^K}$ and let $s_1,\ldots,s_K$ be a prime-field basis.
Use slope zero at the hub and multiplication by $s_i^{-1}$ at the $i$th outer vertex.
Compare this source with the one obtained by replacing $s_K$ by $\sum_{i<K}s_i$.
In both sources the slopes are distinct, so all pairs of demands are complementary and the joint ranks agree.

For any set $J$, $W(D)$ is zero if $D$ consists of relations among the $s_i$ indexed by $J$, and is all of $V_0$ otherwise.
Thus
\[
 f_h(J)=\min\{K,h\dim_{\F_p}\langle s_i:i\in J\rangle\}.
\]
All proper edge sets give identical functions for the two sources.
With every $u_e=1$, the least feasible $h$ is one in the first source and $K/(K-1)$ in the second.
At $h=1$ choose $H=\F_p$ in the first source for a one-sample code.
In the second source take the one-dimensional relation space as $D$. The quotient matrix has an identity block and a column of ones, so $t=1$ and all $L_j=2$ in \eqref{eq:graphlower}.
Hence $E_\Gamma\ge 1/(27K-16)$.
\end{example}

The proof has two parts.
A dimension count produces one subspace $H$ for which the spaces $S_eH$ have enough independent representatives.
In the converse we condition on successful inputs and change one $A_e$ at a time. The two vertices missing it allow us to express the change in $X$ as $S_e$ applied to the difference of two random vectors with the same conditional law.
The essential point is to use one such law for \emph{every} edge.

\subsection{Linear codes for the graph criterion}\label{s:graphcodes}

For rational data let $d_0$ clear all denominators, including that of $h$.
The following claim is proved in the Appendix by counting kernels of random block matrices.
The count is related to the subspace conditions for blow-ups of matrix spaces~\cite{IQS}.
There is a length $n$ divisible by $d_0$ and a space $H\le V_0^n$ of dimension $nh$ such that, simultaneously for all $J$,
\begin{equation}\label{eq:simul}
 \dim\sum_{e\in J} S_eH\ \ge\ n\big(u(J)-\Delta\big).
\end{equation}
Here and below operators act on all copies separately.

Use $nu_e$ positions of type $e$. By Rado's theorem~\cite{Rado} we can find $nb-n\Delta$ independent vectors, each in $S_eH$ for its assigned type and using at most $nu_e$ positions of that type.
Indeed append the same auxiliary space of dimension $n\Delta$ to every allowed space. Now all positions admit independent representatives by \eqref{eq:simul}, and projection back loses at most $n\Delta$ dimensions.

Extend these vectors to a basis of $V_0^n$. Write the input as $X=X_0+\sum_e X_e$ using the added basis vectors for $X_0$ and the chosen vectors of each type for $X_e$.
Send $X_0$ on a temporary common link of rate $\Delta$ and the coordinates of $X_e$ in $A_e$.
For every edge choose an endpoint $i(e)$.
Send on $F$ the coset modulo $H$ of $Y+\sum_{e}T_{i(e)}X_e$.
Vertex $i$ knows $X_0$ and all $X_e$ on nonincident edges. It obtains $B_i+H$ since $(T_i-T_{i(e)})X_e\in H$ on incident edges.
Its private link supplies the remaining $nh$ coordinates.
The center receives the entire decomposition of $X$.
Guessing zero for $X_0$ gives success probability $p^{-n\Delta}$, and if $\Delta=0$ the code is exact.

For real data, rational approximation on the face suffices. Indeed \eqref{eq:graphcriterion} consists of finitely many rational linear inequalities.
The exponent varies by at most the sum of absolute changes in the rates, by fixing the most frequent excess symbols as in \lemref{le:exp}. Thus the upper bound extends by continuity.

\subsection{Two entropy inequalities}

We use the entropy form of additive combinatorics~\cite{Tao}. All entropies in this section are in base $p$.
For $P,Q,R$ independent conditional on $C$, the Ruzsa triangle inequality gives
\begin{equation}\label{eq:RT}
 H(P-R\mid C)\le H(P-Q\mid C)+H(Q-R\mid C)-H(Q\mid C).
\end{equation}
Indeed the two differences on the right determine the one on the left, and jointly retain entropy $H(Q\mid C)$ even given the endpoints.

\begin{lemma}[Sums with an arbitrary coupling]\label{le:sum}
Suppose all $2L$ variables $Z_i,Z_i'$ have a common conditional law given $C$, of conditional entropy $v$. No independence among them is assumed.
For two fresh independent draws $U,V$ given $C$ from this law suppose
$H(U-V\mid C)\le v+d$.
Then
\begin{equation}\label{eq:sum}
 H\Big(\sum_{i=1}^L(Z_i-Z_i')\ \Big|\ C\Big)\le v+(4L-2)d .
\end{equation}
\end{lemma}
\begin{proof}
List the signed terms as $P_1,\ldots,P_{2L}$, starting with a positive and ending with a negative term.
Take $2L-1$ fresh draws $W_i$ independently given $C$, set $W_0=W_{2L}=0$, and form $P_i+W_{i-1}-W_i$.
The first and last of these have conditional entropy at most $v+d$. Every interior term has conditional entropy at most $v+2d$.
Indeed for independent draws $U,V,W$ given $C$,
\[
 H(U+V-W\mid C)\le H(U-W\mid C)+H(V-W\mid C)-v
\]
by data processing from $U-W$ to $U-W+V$ for the information about $U$. Negating and interchanging the draws handles negative terms.
The new list determines the original sum, and given the original list it determines the $2L-1$ fresh draws.
Subtracting $(2L-1)v$ from the sum of the entropy bounds gives \eqref{eq:sum}.
\end{proof}

\subsection{A common conditional law for the edges}\label{s:anchor}

Fix a length $n$ code of joint success probability $\epsilon>0$.
For the rest of the converse condition the uniform inputs on joint success. Put $a=-\log_p\epsilon$, $w=nh$ and $A=(A_e)_{e\in\mathcal E}$.
Thus $H(X,Y)=2nb-a$, and $X$ is a function of $A$.
For a vertex $i$ let $I_i$ be the set of edges it reads.
Decodability and the private capacity imply
\begin{equation}\label{eq:leaf}
 H(B_i\mid F,A_{I_i})\le w .
\end{equation}
Define nonnegative entropy losses
\begin{equation}\label{eq:loss}
 \alpha=nb-H(A\mid F),\quad
 \eta=w-v,\quad v=H(Y\mid F,A).
\end{equation}
Since $H(A,Y\mid F)=H(X,Y\mid F)$ and $H(F)\le nb-w$, we have
\begin{equation}\label{eq:sumloss}
 \alpha+\eta\le a,\qquad H(A\mid X)\le a .
\end{equation}
The second bound uses $H(A)\le nb$ and $H(X)\ge nb-a$.
All entropy bounds allow for the floors in the alphabets.

Denote the conditional law of $Y$ given $(F,A)$ by $\mu_A$, suppressing $F$ from the notation.
For independent draws $Y,Y'$ given $(F,A)$ define the nonnegative excess entropy
\begin{equation}\label{eq:dnoise}
 d=H(Y-Y'\mid F,A)-v.
\end{equation}
If there is an edge $e=ij$ with $u_e=h$, then
\begin{equation}\label{eq:balancednoise}
 d\le\alpha+3\eta.
\end{equation}
To see this, condition on $C_0=(F,A_{\mathcal E\setminus\{e\}})$.
Form $B_i'=Y'+T_iX$ and $B_j'=Y'+T_jX$.
Each of the four outputs $B_i,B_i',B_j,B_j'$ has conditional entropy at most $w$ by \eqref{eq:leaf}. Jointly they determine $(X,Y,Y')$, whose conditional entropy is at least $w-\alpha+2v$ since $H(A_e\mid C_0)\ge w-\alpha$.
Now $Y-Y'$ is a common function of $(B_i,B_i')$ and $(B_j,B_j')$.
Its entropy given $C_0$ is at most their conditional mutual information, at most $4w-(w-\alpha+2v)=v+\alpha+3\eta$.
Further conditioning proves \eqref{eq:balancednoise}.
We will first keep $d$ explicit, then handle the case where no edge attains $h$.

In the next two steps $F$ may include auxiliary variables.
We allow any nonnegative $\eta$ such that $H(B_i\mid F,A_{I_i})\le v+\eta$ for every vertex, and read $w$ in these steps as $v+\eta$.
We require only the bounds on the alphabets of $A$, the relation $X=X(A)$, and $H(A\mid X)\le a$.
The parameters $\alpha,v,d$ are always computed with the current $F$.

\begin{lemma}[Reference distribution]\label{le:ref}
One can couple $A$ to a second label tuple $\widehat A$ with the same conditional law given $F$ so that
\begin{align}
 I(A;\widehat A\mid F)&\le(t-1)\alpha+t\eta,\label{eq:weak}\\
 H(Y-Z\mid F,A,\widehat A)&\le v+t(2d+\eta),\label{eq:near}
\end{align}
where $Y,Z$ are independent draws from $\mu_A,\mu_{\widehat A}$ given the labels and $F$.
\end{lemma}
\begin{proof}
Partition the edges into $t$ groups, assigning each edge to a covering vertex incident to it.
Process the groups in order. At the group $G$ assigned to $i$, start with the current tuple $P$, draw $B_i$ according to its conditional law given $F,P$, and draw a fresh tuple $Q$ conditional on $C_1=(F,P_{\mathcal E\setminus G})$ and $B_i$.
All these laws are obtained from the success-conditioned code. In particular $P,Q$ are conditionally independent copies given $(C_1,B_i)$, and $Q$ has the same marginal law as $P$ given $F$.
This operation changes only the labels in $G$.

The entropy of the newly drawn labels given the past, including $B_i$, is at least $nu(G)-\alpha-\eta$.
Indeed, $H(P_G\mid C_1)\ge nu(G)-\alpha$, while $H(B_i\mid C_1)\le w$ and $H(B_i\mid F,P)=v$.
The final tuple retains each group once. By the chain rule its entropy given $F$ and the starting tuple is at least $nb-t(\alpha+\eta)$.
Subtracting from $nb-\alpha$ proves \eqref{eq:weak}.

For this same step, conditional independence gives $H(B_i\mid F,P,Q)\ge 2v-H(B_i\mid C_1)\ge v-\eta$.
Take fresh independent draws from $\mu_P,\mu_Q$ and shift them by $T_iX(P),T_iX(Q)$ respectively, where $X(P)$ is the center output from $P$.
Given $(F,P,Q)$ these shifted draws are independent of each other and of the shared $B_i$.
Each shifted draw minus $B_i$ has entropy at most $v+d$ given $(F,P,Q)$, by dropping the other label tuple and applying \eqref{eq:dnoise}.
Apply \eqref{eq:RT} with $B_i$ in the middle. The entropy of the difference of the two fresh draws given $(F,P,Q)$ is at most $v+2d+\eta$, since the shifts are known.

Finally, condition on the entire path of label tuples and draw one independent sample of $\mu$ at each tuple.
Each adjacent bound still holds on average since the fresh draws depend only on their own labels and $F$.
Applying \eqref{eq:RT} along the path subtracts $v$ at every intermediate tuple.
The law of the two endpoint draws depends only on the endpoints and $F$. This proves \eqref{eq:near}.
\end{proof}

\subsection{Changing the labels in a prescribed set}

\begin{proof}[Converse in \thmref{th:graph}]
Fix $C=(F,\widehat A)$ as side information, using \lemref{le:ref}.
Starting with $A$ from the lemma, process the edges in $J$ once each.
At the current tuple $P$ and edge $e=ij$ draw $Y,Z$ independently from $\mu_P,\mu_{\widehat A}$ given $P,C$.
Write $X=X(P)$ and keep fixed the variables
\begin{equation}\label{eq:tags}
 C,\quad P_{\mathcal E\setminus\{e\}},\quad
 U=Y+T_iX,\quad V=Y+T_jX-Z .
\end{equation}
Draw $(P',Y',Z')$ as an independent copy of $(P,Y,Z)$ conditional on \eqref{eq:tags}.
Use $P'$ as the next tuple, drawing fresh auxiliary variables in the next step.
This transition preserves the joint distribution of the current tuple and $C$.
In particular every $Z,Z'$ has law $\mu_{\widehat A}$ given $C$.
Subtracting the two equalities for the fixed outputs gives
\begin{equation}\label{eq:step}
 X(P')-X(P)= S_e(Z-Z') .
\end{equation}

We bound the cost in entropy of keeping both outputs fixed.
Write $P_-=P_{\mathcal E\setminus\{e\}}$. First, $H(U\mid C,P_-)\le w$.
Also $H(V\mid C,P_-)\le v+t(2d+\eta)+\eta $.
Indeed \eqref{eq:near} bounds $H(V\mid C,P)$, and by data processing
\[
 I(V;P_e\mid C,P_-)\le I(Y+T_j X;P_e\mid C,P_-)\le w-v.
\]
Here $Z$ is fresh and its law depends only on $C$.
Given $C,P$, the outputs $U,V$ determine both fresh draws of joint entropy $2v$.
Thus fixing the outputs costs at most $t(2d+\eta)+2\eta$ in entropy of $P_e$.
Using \eqref{eq:weak} as well, we obtain
\begin{align}
 H(P'_e\mid C,P_-,U,V)
 &\ge nu_e-\alpha-I(A;\widehat A\mid F)\notag\\
 &\hspace{1em}{}-t(2d+\eta)-2\eta\notag\\
 &\ge nu_e-t\alpha-(2t+2)\eta-2td .\label{eq:refresh}
\end{align}

Let $A^0,A^1$ denote the initial and final tuples and set $X_\Delta=X(A^1)-X(A^0)$.
Each newly sampled coordinate is retained. Conditional on \eqref{eq:tags} the draw is independent of the previous history.
Applying the chain rule as in \lemref{le:ref} and using $H(A^1\mid X(A^1))\le a$ gives
\begin{equation}\label{eq:high}
\begin{aligned}
 H(X_\Delta\mid C,A^0)
 &\ge nu(J)-a\\
 &\quad{}-|J|\big(t\alpha+(2t+2)\eta+2td\big).
\end{aligned}
\end{equation}

Let $(c_{je})$ be the chosen integer matrix in \thmref{th:graph}.
Modulo $W(D)$ the linear map $z\mapsto\sum_{e\in J}z_e S_e$, viewed as a map to operators with values in $V_0/W(D)$, factors through this matrix.
By summing \eqref{eq:step}, the projection of $X_\Delta$ modulo $W(D)^n$ is therefore determined by the $l$ vectors
\[
 \sum_{e\in J}c_{je}(Z_e-Z'_e)\qquad(1\le j\le l),
\]
where the variables are indexed by their step.
The draws in these sums need not be independent.
By \lemref{le:sum} and \eqref{eq:dnoise} each vector has entropy given $C$ at most $v+(4L_j-2)d$.
Consequently
\begin{equation}\label{eq:lowentropy}
 H(X_\Delta\mid C)\le n\dim W(D)+
 \sum_{j=1}^l\big(v+(4L_j-2)d\big).
\end{equation}
Let $g=u(J)-\dim W(D)-lh$ denote the rate discrepancy and put $M=2t|J|+\sum_{j=1}^l(4L_j-2)$.
Whenever $v\le nh$, combining \eqref{eq:high} and \eqref{eq:lowentropy} gives
\begin{equation}\label{eq:master}
 ng+l(nh-v)\le a+|J|\big(t\alpha+(2t+2)\eta\big)+Md .
\end{equation}
With an edge of rate $h$, use the original $F$, so $nh-v=\eta$.
Then \eqref{eq:balancednoise} and \eqref{eq:sumloss} give \eqref{eq:graphlower} with $a/n$ in place of $E_\Gamma$ at every length.

\emph{When no edge attains the private rate.}
We can find a stage with small $d$ by successively adjoining side information to $F$.
Given $F,A$ take an independent copy $Y'$ of $Y$ and set $D_0=Y-Y',\quad F'=(F,D_0)$.
Keep $A,X,Y$ unchanged. By the chain rule,
$v'=H(Y\mid F',A)=2v-(v+d)=v-d$.
For any vertex $i$, $D_0=B_i-B_i'$, where $B_i'=Y'+T_iX$.
Hence
\begin{align*}
 H(B_i\mid F',A_{I_i})
 &\le 2(v+\eta)-H(D_0\mid F,A_{I_i})\\
 &\le v'+2\eta .
\end{align*}
Moreover $I(D_0;A\mid F,A_{I_i})\le2\eta$ by data processing through the pair $(B_i,B_i')$, whose entropy given $F,A$ is $2v$.
For each group $G$ assigned to vertex $i$ in \lemref{le:ref}, this gives
\[
 H(A_G\mid F',A_{\mathcal E\setminus G})\ge nu(G)-\alpha-2\eta
\]
since $I_i\subseteq\mathcal E\setminus G$.
Summing over groups by the chain rule gives $\alpha'\le t(\alpha+2\eta)$, and we may use $\eta'=2\eta$.

Starting from \eqref{eq:loss}, repeat this enlargement. At step $j\ge0$ we have
\[
 v_{j+1}=v_j-d_j,\qquad
 \alpha_j+\eta_j\le(2t+2)^j a .
\]
Among the first $m$ steps some $d_j$ is at most $nh/m$, since $v_0\le nh$ and all $v_j\ge0$.
Using \eqref{eq:master} at that step yields for every $m\ge1$
\begin{equation}\label{eq:anyh}
 \frac an\ge
 \frac{[g-Mh/m]_+}{1+|J|(2t+2)^m}.
\end{equation}
If $g>0$, choose $m>Mh/g$ independently of the code and of $n$.
Thus the exponent is positive, excluding the zero-error closure by continuity.
This completes the proof even when every edge has rate strictly below $h$.
\end{proof}

\subsection{The triangle and the four-decoder converse}\label{s:triangle}

At \eqref{eq:starbudget}, suppose $k=k(T)>b/3$.
A maximizing eigenvalue has minimal polynomial $g$ of degree $r\le2$.
On the quotient by $\im g(T)$, the three operators $\id,T^{-1},(T-\id)^{-1}$ are combinations of $\id,\ldots,T^{r-1}$ since $g$ is relatively prime to $x(x-1)$.
Their coefficient matrix modulo $g$ has rank $r$.
For its kernel $D$, $W(D)\subseteq\im g(T)$.
The roots of $g$ are distinct with common geometric multiplicity $k$, so $\dim\ker g(T)=rk$.
Taking all three edges in \eqref{eq:graphlower} gives a numerator at least $r(k-b/3)>0$.
The conversion to original-field units divides rates and exponents by $s$, as is seen at lengths divisible by three.

\begin{proof}[Completion of the proof of \thmref{th:main}]
Lemma~\ref{le:uniform} forces \eqref{eq:uniform}.
Sections~\ref{s:obstructions} and~\ref{s:dimension} then leave only \eqref{eq:simple} and the complementary case.
The latter is settled by \secref{s:construction} and the preceding triangle bound.
All rejected cases provide rational cut-feasible budgets with positive exponent.
In the accepted cases rational points are achieved by the stated linear codes.
Closure gives the whole cut region since it is a rational polyhedron.
Increasing the common rate by $e_{\rm cut}(R)$ makes every cut feasible, so \lemref{le:exp} gives equality of the two exponents.
\end{proof}

\subsection{Arbitrary sets of missing receivers}\label{s:hyper}

The same method gives a linearity theorem without an invertibility hypothesis.
Let $X,Y$ be independent and uniform on $\F_p^b,\F_p^c$ respectively, with arbitrary linear maps $T_i:\F_p^b\to\F_p^c$.
As before the center demands $X$ and each vertex demands $Y+T_iX$.
Now $A_e$ is missed by an arbitrary set $M_e$ of vertices and is read by the center. Keep $\sum_e u_e=b$, rate $c-h$ to all vertices, and private rate $h$ at each, with $0\le h\le c$.
For $H\le(\F_p^c)^n$ set
\begin{equation}\label{eq:preimage}
\begin{aligned}
 P_e(H)&=\{x:(T_i-T_j)x\in H\ \forall i,j\in M_e\},\\
 P_J(H)&=\sum_{e\in J}P_e(H).
\end{aligned}
\end{equation}

\begin{theorem}[Linearity on the common face]\label{th:hyper}
The following are equivalent.
\begin{enumerate}
\item The optimal success exponent is zero.
\item Along some sequence $n\to\infty$ there are subspaces $H$ with $\dim H\le nh+o(n)$ and $\dim P_J(H)\ge nu(J)-o(n)$ for every $J$.
\item The rates lie in the closure of the prime-field linear zero-error region.
\end{enumerate}
At any fixed length clearing the denominators, even an arbitrary zero-error code exists if and only if 2) holds at that length with both error terms zero.
\end{theorem}
\begin{proof}
Under 2), enlarge $H$ if necessary to dimension at least $\lceil nh\rceil$.
Apply the construction of \secref{s:graphcodes} with $P_e(H)$ replacing $S_eH$, rounding positions up and using $o(n)$ additional symbols.
Choose $i(e)\in M_e$ when nonempty and use zero slope otherwise.
The common extra coordinates can be duplicated on one center description and on $F$. This proves 3), which implies 1) by continuity.

For fixed-length necessity, the center's messages have exactly as many tuples as there are values of $X$, so $A$ is a bijective function of $X$.
Fix $F$ at any label. For each $X=x$, the possible $Y$ form a set $D_x$ of size $p^{nh}$.
Indeed each vertex has at most that many private labels, and for each $x$ the sets over all $F$ must cover $(\F_p^c)^n$.
If two tuples differ only at $e$, then $D_x+T_i x=D_{x'}+T_i x'$ for every $i\in M_e$, since both fill the same private output list.
Fix the labels missed by nobody. All remaining tuples are connected by single-coordinate changes, so the $D_x$ are translates and have one translation stabilizer $H$ of dimension at most $nh$.
Subtracting the equalities for two missing vertices gives $x-x'\in P_e(H)$.
Varying the labels in $J$ gives $p^{nu(J)}$ distinct inputs in one coset of $P_J(H)$, as required. If $J$ includes a universally read label the bound is automatic.
The reverse implication uses the same code with no extra symbols.

Suppose 1) holds. If every missing set is empty, use $H=0$. Otherwise, sets $M_e=\varnothing$ can be handled by including their labels in the side information $F$ and omitting them from the resampling. Conditioning on them leaves the other labels with total deficit at most $\alpha$ and does not change $v$. Every $J$ containing such an edge already has $P_J(H)=(\F_p^b)^n$.

Recall that $I_i$ indexes the labels read by vertex $i$. We have $a=o(n)$. Equations~\eqref{eq:loss}--\eqref{eq:dnoise}, \lemref{le:ref} and the side-information enlargement still apply, with $H(X,Y)=n(b+c)-a$, $H(F)\le n(c-h)$ before enlargement and any vertex cover of the nonempty $M_e$.
Indeed those steps used just one missing vertex per label.
Let $m\to\infty$ slowly enough that $(2t+2)^m a=o(n)$. As in \eqref{eq:anyh} choose a stage with $\alpha,\eta,d=o(n)$.
Take $C=(F,\widehat A)$ and $Y,Z$ from \lemref{le:ref}.

Use the bounded-torsion theorem of Gowers, Green, Manners and Tao~\cite[Th.~1.3]{GGMT} on the law of $Z$ at each $C$.
For conditionally independent copies $Z,Z'$ the average excess $H(Z-Z'\mid C)-H(Z\mid C)$ is $d$.
The theorem gives subspaces $H_C$ and, with $U$ uniform on $H_C$ independently given $C$,
\[
 H(Z-U\mid C)-\tfrac12(v+\mathbb E\dim H_C)\le C_p d,
\]
where $C_p$ depends only on the prime. Since $H(Z-U\mid C)=\mathbb E\dim H_C+H(Z\bmod H_C\mid C)$ dominates both $v$ and $\mathbb E\dim H_C$, we obtain
$\mathbb E\dim H_C=v+o(n)$ and $H(Z\bmod H_C\mid C)=o(n)$.
Using \eqref{eq:RT} on $Y,Z,U$ given $C,A$ and then \eqref{eq:near} gives $H(Y\bmod H_C\mid C,A)=o(n)$.
Hence $H(B_i\bmod H_C\mid C,A_{I_i})=o(n)$
since dropping the other labels costs at most $I(B_i;A\mid C,A_{I_i})\le\eta$.

For $e\in J$, given $C$ and all labels except $A_e$, the outputs modulo $H_C$ at vertices in $M_e$ determine $X$ modulo $P_e(H_C)$ by taking differences.
Thus $Q=X\bmod P_J(H_C)$ has entropy $o(n)$ under that conditioning, as the number of vertices is fixed.
By \eqref{eq:weak}, $H(A_e\mid C,A_{\mathcal E\setminus\{e\}},Q)\ge nu_e-o(n)$.
Summing by the chain rule gives
\[
 nu(J)-o(n)\le H(A_J\mid C,Q)\le a+\mathbb E\dim P_J(H_C),
\]
where the last bound uses $H(A\mid X)\le a$.
Finally approximate the finitely many averages by rational time sharing and take direct sums of the corresponding $H_C$.
The spaces in \eqref{eq:preimage} commute with these direct sums. The resulting longer blocks satisfy 2).
\end{proof}

Only the general missing-set test involves a limit. The graph test is finite and independent of the bounded-torsion theorem.

\section{All fifteen links on a face of the cut region}\label{s:fullface}

Return to the complementary demands \eqref{eq:star} over $\F_p$.
We characterize the entire face of the cut region on which
\begin{equation}\label{eq:faceall}
 L_4=b,\qquad L_{4i}=2b\quad (1\le i\le3).
\end{equation}
No link is forbidden.
Among the eight descriptions seen by the center, of total rate $b$, let $a=R_4$, $u_i=R_{i4}$ and $u=u_1+u_2+u_3$.
Among the leaf-only descriptions let $F$ have rate $b-h$ on $123$ and $G_i$ have rate $g_i$ on the two leaves other than $i$.
By \eqref{eq:faceall} leaf $k$ has private rate $p_k=h-g_i-g_j$ for $\{i,j,k\}=\{1,2,3\}$.
The remaining cuts apart from nonnegativity reduce to $a+u_i+g_i\le h$, by considering the pair opposite $i$.
Define $r=h-a,\quad s=(a-\min_k p_k)_+$.
In particular $0\le s\le \min(a,r)$ since each $g_i\le r$.

List the invariant factors of $T$ in decreasing divisibility order, padding by ones to length $b$.
Let $D_T(j)$ be the sum of the first $j$ degrees, interpolated linearly between integers.
For $T_n=T^{\oplus n}$ write $\Pi_j$ for the product of its factors after position $j$.
For a polynomial $f$ put $\sigma_v(f)=\max\{\deg g:g\mid f,\ \deg g\le v\}$.

\begin{theorem}[Full center face]\label{th:full}
A cut-feasible tuple on \eqref{eq:faceall} lies in the lossless region if and only if
\begin{equation}\label{eq:prefix}
 \max(r,u)+s\le D_T(r).
\end{equation}
Every rational tuple passing the test has a finite prime-field linear zero-error code.
If the inequality fails, the optimal success exponent is positive.

For any length $n$ clearing the rates, a zero-error code exists if and only if
\begin{equation}\label{eq:tail}
 n\max(h,a+u)\le nD_T(r)+\sigma_{n(a-s)}(\Pi_{nr}).
\end{equation}
Whenever this holds a prime-field linear code suffices at that length. Any rounding loss violates an integer cut in \eqref{eq:faceall}, since these cuts cover all descriptions.
\end{theorem}

When all $g_i=0$ this is a twelve-link face.
For $a=0,u=b$ there, \eqref{eq:prefix} reduces to $k(T)\le h$, since $k(T)$ is the number of nonconstant invariant factors.
For $r=0$, \eqref{eq:tail} recovers the invariant-subspace condition of \thmref{th:delay} for complementary demands after relabeling and a change of variables.

\begin{example}[Matching characteristic polynomials]\label{ex:jordan}
Over $\F_3$ take eigenvalue $2$ with Jordan block sizes $(4,1,1)$ or $(2,2,2)$.
The characteristic polynomials, geometric multiplicities and all joint ranks agree.
Set $a=3$, $h=4$, all $u_i=1$ and all $g_i=0$.
The first source admits a one-sample code by \eqref{eq:tail}, while for the second $D_T(1)=2<3$ and even nonlinear success decays exponentially.
\end{example}

\subsection{A dimension bound}

Write $D_i=T_j-T_k$ with either orientation, where $i,j,k$ are distinct leaves.
For the finite-length proof absorb the length into all dimensions and rates.
We use subspaces $W\subseteq H$ such that
\begin{equation}\label{eq:flag}
\begin{aligned}
 &\dim H=h,\quad \dim W=a,\quad W+TW\subseteq H,\\
 &\dim(W+TW)\ge a+s,\quad
 \dim(H+TH+T^2H)\ge a+u .
\end{aligned}
\end{equation}
The three spaces $D_i^{-1}H$ are $H,T^{-1}H,(T-\id)^{-1}H$ in some order. The sum of any two has dimension $\dim(H+TH)$ and their total sum has dimension $\dim(H+TH+T^2H)$, by multiplication by $T$, $T-\id$ or $T(T-\id)$.

Restriction to an invariant subspace replaces each invariant factor by a divisor.
Indeed for an irreducible $g$ the number of primary blocks of exponent at least $j$ is
$\dim(\ker g(T)\cap\im g(T)^{j-1})/\deg g$,
which cannot increase upon restriction.
Also, the largest dimension of a subspace generated by $r$ vectors and their iterates is $D_T(r)$.
There are at most $r$ blocks for each primary factor by reducing the generated module modulo that factor, and the first $r$ cyclic summands attain the bound.

Let $U$ be the invariant span of $H$.
Choose $s$ vectors in $W$ whose images are independent modulo $W$ and take $r-s$ further vectors completing those images and $W$ to $H$.
The invariant span of the $r$ chosen vectors, together with $W$, equals $U$ since $TW\subseteq H$.
As the first $s$ vectors already belong to $W$,
\begin{equation}\label{eq:flagbound}
 \dim U-D_{T|U}(r)\le a-s.
\end{equation}
The left side is a degree of a divisor of the tail product $\Pi_r$.
Since $\dim U\ge\max(h,a+u)$ and $D_{T|U}(r)\le D_T(r)$, this proves \eqref{eq:tail} for any flag \eqref{eq:flag}.
In the original units each invariant factor occurs $n$ times in $T_n$, so $D_{T_n}(nr)=nD_T(r)$.

\subsection{Why an arbitrary zero-error code gives a flag}

Duplicate each $G_i$ on its recipients' private links.
The fixed-length argument of \thmref{th:hyper} gives the stabilizer $H$ of a $Y$-fiber of $F$, with the universally read label fixed.
Enlarge $H$ to dimension $h$.
The bound on the center private and three pair descriptions in \eqref{eq:preimage} gives $\dim(H+TH+T^2H)\ge a+u$.

Fix all center labels except the private one.
The resulting $X$ values number $p^a$. Take an $a$-space $W$ in the span of their differences.
For each $i$, the fibers of $(F,G_i)$ in $Y$ translate along changes of the center private label using either of its two recipients' slopes, by the same counting argument.
Hence $D_i W$ stabilizes each such fiber and the fiber of $F$.
In particular $W+TW\subseteq H$.
At a fixed $X$, fixing $F,G_i,G_j$ leaves exactly $p^{p_k}$ values of $Y$, by tightness at the pair $4k$.
This fiber is invariant under $D_iW\cap D_jW$, of dimension $2a-\dim(W+TW)$.
Thus $\dim(W+TW)\ge a+s$, completing \eqref{eq:flag}.

\subsection{Constructing the code}

Assume the finite test \eqref{eq:tail} with length absorbed.
Take the first $r$ cyclic summands together with an invariant space $K$ of dimension $\sigma_{a-s}(\Pi_r)$ inside the remaining summands, using primary block lengths as in \thmref{th:delay}.
Call their sum $U$. Then $\dim U\ge\max(h,a+u)$.
For $r=0$ take $W=H=K$.
Otherwise balance the first $r$ summands into $r$ lists of iterates as in \lemref{le:split}.
Take $H$ to be $K$ plus nonempty prefixes totaling $h-\dim K$ vectors.
Give the prefixes lengths differing by at most one, assigning longer prefixes to longer lists first.
The unused lengths then also differ by at most one.
Put $W$ equal to $K$ plus the same prefixes with the last vector of each removed.
At least $s$ prefixes have length at least two since $a-\dim K\ge s$ and $s\le r$.
Thus $TW\subseteq H$ and $\dim(W+TW)\ge a+s$.
For $j=1,2$,
\[
 \dim(H+TH+\cdots+T^jH)=\min(\dim U,h+jr).
\]
Indeed each step includes the next vector of each unfinished list and adds at most $r$ dimensions.

It remains to choose $u_i$-spaces $W_i\subseteq D_i^{-1}H$, independent together with $W$, so that for $K_i=D_i(W+W_i)$,
\begin{equation}\label{eq:pairforms}
 \dim(K_i\cap K_j)\le h-g_i-g_j .
\end{equation}
For independence alone apply Rado's theorem modulo $W$. Every nonempty sum of the three spaces has dimension at least $a+\sum u_i$ over its indices before quotienting, by $u_i\le r$ and the preceding formula.

Write $s_0=\dim(W+TW)-a$ and $m=r-s_0$.
On $P_i=D_i^{-1}H/W$ the map $D_i$ induces a surjection $f_i$ onto $Z=H/(W+TW)$ of dimension $m$.
For each pair $i,j$ we need $d_{ij}=(u_i+u_j+g_i+g_j-r-s_0)_+$
independent images in $Z$ from its two lists. This is exactly \eqref{eq:pairforms}, since $D_iW+D_jW=W+TW$.
We have $d_{ij}\le\min(m,u_i+u_j)$ by the cuts and $s_0\ge s$.

Designate any $d_{ij}$ columns of each pair for its test.
Specialize the columns successively, keeping one global independence minor nonzero as a polynomial in the remaining columns, as in \lemref{le:fourfield}.
For each pair test using the current column also avoid the inverse image of the span of previously chosen designated images.
Each column thus has at most three proper subspaces to avoid, which suffices for $p\ge3$.

\paragraph{Binary choices}
Two hyperplanes cover at most $3/4$ of a binary space. A third subspace of codimension at least two cannot cover the rest since all contain zero.
A pair test forbids a hyperplane only at its last designated column with $d_{ij}=m$.
For $m\le1$ the pair restrictions on the same column are identical when present.
For $m\ge2$ the pairs with $d_{ij}=m$ form a clique on indices with $u_i+g_i=r$.
We need only treat the full clique.

Order $u_1\ge u_2\ge u_3$, so $u_2+u_3\ge m$.
If $u_1+u_2>m$, put two columns of list 1 last.
Designate the last for pair $13$ and the penultimate for $12$, omitting the last from $12$.
The last designated columns for the three pairs are now distinct.
Otherwise $u_i=m/2=d$ for every $i$.

If $s_0>0$, reserve a nonzero vector $q\in\ker f_3$ and $d-1$ other vectors of $P_3$ that admit an independent completion by $d$ vectors from each of $P_1,P_2$.
Rado's theorem permits this. For subfamilies containing the kernel but not $P_3$ use $\dim P_i=2d+s_0\ge2d+1$.
Choose lists 1 and 2 preserving independence with these reserved vectors and satisfying their one pair test.
Reselect the $d-1$ ordinary vectors of list 3, preserving an independence minor with $q$ and requiring both pair tests.
Each pair restriction still has codimension at least two during these choices.
For the last column avoid two pair hyperplanes, and add $q$ if necessary for independence, without changing the image.

If $s_0=0$, $W$ is invariant. We may reselect $H/W$ in the quotient, of ambient dimension $b'=b-a\ge3d$.
Write $T$ for the induced operator and $M=(T-\id)^{-1}$.
Choose a matrix $L$ of $d$ columns such that $[L,ML]$ has rank $2d$. Indeed $M$ has no binary eigenvalues, so the first $d$ cyclic summands have total dimension at least $2d$, and list balancing applies.
Take a uniformly random $d$-column matrix $E$ independent modulo the span of $[L,ML]$.
With positive probability $[E,T(L-E)]$ has rank $2d$.
In a dependence $Ex=T(L-E)y$, the cases $x=0$ and $x=y$ with $y\ne0$ would put $Ey$ in the forbidden span.
For $x,y$ independent, given $Ey$ there are $2^{b'}-2^{2d+1}$ equally likely choices of $Ex$.
For $d\ge2$ this exceeds the $(2^d-1)(2^d-2)$ possible ordered independent pairs, and for $d=1$ no such pair exists.

Take $H/W$ spanned by $E,T(L-E)$.
In the order $D_i=\id,T,T-\id$, use the three lists
\[
 E,\qquad L-E,\qquad M\big(E+T(L-E)\big).
\]
The last equals $ML+L-E$, giving global independence. The image lists are two bases of complementary spaces and their columnwise sum.
This finishes the choices in all fields.

\paragraph{Delivering the descriptions}
Now $\dim K_i^\perp\ge g_i$ in $H^*$ and $\dim(K_i^\perp+K_j^\perp)\ge g_i+g_j$ by the cuts and the definition of $s$.
Choose $g_i$ forms in $K_i^\perp$ so any two lists together are independent, using the same minor argument with only two tests per form.
Use $W,W_i$ for the private and pair components of $X$ at the center and complete them to a direct decomposition using the other center descriptions.
Send $F$ by the coset construction of \secref{s:graphcodes}.
For $G_i$ extend its chosen forms to the entire space and apply them to $Y$ plus a correction per component of $X$.
Use the slope of a recipient missing that component, or zero if both see it.
For a component missed by both, the choices agree under the forms since the component is in $W+W_i$.
Each leaf obtains the intended evaluations and its coset modulo $H$. The private rate completes its basis.

For rational rates satisfying \eqref{eq:prefix} start at a length $n$ clearing the rates.
The desired tail degree is $\min(n(a-s),\deg\Pi_{nr})$.
Include irreducible factors with multiplicity until the next would exceed this degree.
If the target is not yet reached and that next degree is $j$, repeat the block $j$ times, taking $j$ copies of the factors already used and as many copies of the next as the original gap.
This realizes the target after scaling, so \eqref{eq:tail} holds at the new length since $\max(h,a+u)\le b$.
Thus a length at most $bn$ suffices.
Rational approximation gives real-rate achievability in the closure, since \eqref{eq:prefix} is piecewise linear with rational data.

\subsection{Three conditional laws for the converse}

Restore the original rates. Suppose the exponent is zero. We condition on success with entropy loss $o(n)$ and recover a flag in expectation.
Choose $k$ minimizing $p_k$, and denote the other two indices by $i,j$.
Write $A=(N,R)$ for all center descriptions, with $N$ the private one.
Thus $X=X(A)$, $H(A\mid X)=o(n)$ and $H(N\mid R)\ge na-o(n)$.
The output $B_k$ satisfies $H(B_k\mid A)=nb-o(n)$.
Moreover the leaf-only descriptions it reads are determined up to $o(n)$ entropy by $B_k$ and the center descriptions it reads.
Indeed their joint alphabet has at most $p^{nb}$ values and, together with the latter descriptions, they determine $B_k$.

Apply the side-information enlargement and bounded-torsion argument of \thmref{th:hyper} separately to $F,\quad (F,G_i),\quad (F,G_j)$.
For a starting tuple of rate $b-w$, each leaf reading it needs at most $w$ other units besides center descriptions, and $H(Y\mid A,\text{tuple})\ge nw-o(n)$.
Use all three leaves for $F$. For the other two tuples use just the two recipients, varying $N$ only and including $R$ in the side information. Indeed $H(N\mid R,\text{tuple})\ge na-o(n)$ since the tuple has entropy at least $n(b-w)-o(n)$ even given $A$.
Use conditionally independent auxiliary draws for the three enlargements given the original record.
Index the resulting side information by $Q_0,Q_i,Q_j$, respectively, and write $H_l=H_l(A,Q_l)$ for the subspaces obtained at the actual labels, $v_l=H(Y\mid A,Q_l)$.
Thus, for each participating vertex $z$,
\begin{align}
 \mathbb E\dim H_l&=v_l+o(n),&
 H(Y\bmod H_l\mid A,Q_l)&=o(n),\label{eq:reg1}\\
 H(B_z\mid R,Q_l)&\le v_l+o(n).\label{eq:reg2}
\end{align}
For $F$, duplicating pair messages privately gives a code in the setting of \thmref{th:hyper}.
The argument there for the center private and pair labels gives
\begin{equation}\label{eq:quotbound}
 n(a+u)\le\mathbb E\dim(H_0+TH_0+T^2H_0)+o(n).
\end{equation}
Indeed the reference labels have the same marginal law as the actual labels given $Q_0$.
It remains to find in $H_0$ a counterpart of the space $W$ in \eqref{eq:flag}.
\subsection{Aligning the three subspaces}

Let $Z=(B_k,Q_0,Q_i,Q_j)$.
We first claim
\begin{equation}\label{eq:hide}
 I(N;Z\mid R)=o(n).
\end{equation}
This holds for $B_k,F,G_i,G_j$ by the preceding entropy bounds.
Each added difference has the form $B_k-B_k'$ for a fresh draw conditional on the labels and the current side information in that enlargement.
Given $R$ and all previously exposed variables, its entropy is at most the current $v+\eta$ by the leaf bound. Given $N$ as well it is exactly $v$, by freshness.
The sum of these costs over the three enlargements is $o(n)$, since the number of steps $m$ was chosen with $(2t_0+2)^m$ times the initial loss still $o(n)$ for the relevant cover size $t_0$.

Draw $\widetilde N$ independently from the conditional law of $N$ given $R,Z$ and put $\widetilde A=(\widetilde N,R)$.
Define $\widetilde Y=B_k-T_k X(\widetilde A)$ and $\widetilde H_l=H_l(\widetilde A,Q_l)$.
The two records have identical marginal laws and
$I(\widetilde N;N,Z\mid R)=o(n)$ by \eqref{eq:hide}.
Conditional on $A,\widetilde A,Q_l$, $B_k$ therefore has entropy at least $v_l-o(n)$.
Both its cosets modulo $H_l,\widetilde H_l$ have entropy $o(n)$ under this conditioning.
Their intersection consequently gives $\mathbb E\dim(H_l\cap\widetilde H_l)\ge v_l-o(n)$.
For every participating vertex $z$, this yields
$H(B_z\bmod\widetilde H_l\mid A,\widetilde A,Q_l)=o(n)$
by \eqref{eq:reg1}.
Removing $N$ costs $o(n)$ by \eqref{eq:reg2} and $I(\widetilde N;N,Z\mid R)=o(n)$, since $B_z$ is determined by $A,B_k$.
Taking differences with $B_k$ gives, for $L=\bigcap_{l=i,j}D_l^{-1}(\widetilde H_l\cap\widetilde H_0)$,
\begin{equation}\label{eq:smalllabel}
 H(X\bmod L\mid R,Z,\widetilde N)=o(n).
\end{equation}

Conditionally on $A$ take independent repetitions of $(Z,\widetilde N)$.
Let $L^{(m)}$ be the intersection of the first $m$ spaces $L$.
For $m$ tending to infinity sufficiently slowly,
$\mathbb E\dim L^{(m)}\ge na-o(n)$.
Indeed the information about $N$ given $R$ in all $m$ draws is at most the sum of their individual costs by conditional independence.
This is $o(n)$ by \eqref{eq:hide}.
The entropy cost of specifying the coset of $X$ in the intersection is also $o(n)$ by \eqref{eq:smalllabel}, and $H(N\mid X)\le H(A\mid X)=o(n)$.
Among the first $m$ intersections some step loses at most $nb/m$ dimensions in expectation.
Write $L_*$ for the preceding intersection, $P$ for the preceding draws and use tildes for the new draw at that step.
Then
\[
 \mathbb E\dim L_*\ge na-o(n),\quad
 \mathbb E[\dim L_*-\dim(L_*\cap L)]=o(n).
\]
Also $I(P;\widetilde N,Z\mid R)=o(n)$ by conditional independence given $A$ and the same information bound.

Put $J=D_i L_*\cap D_j L_*$.
For $l=i,j$, $\mathbb E\dim(J\cap\widetilde H_l)\ge\mathbb E\dim J-o(n)$.
Given $\widetilde A,P,Q_l$, the entropy of $\widetilde Y$ is at least $v_l-o(n)$ and that of its coset modulo $J$ is at most $v_l-\mathbb E\dim J+o(n)$ by \eqref{eq:reg1} and this intersection bound.
Hence given $\widetilde A,P,\widetilde Y\bmod J$, the residual entropy is at most $\mathbb E\dim J$ and remains at least $\mathbb E\dim J-o(n)$ after also revealing either $(F,G_i)$ or $(F,G_j)$.
These messages are deterministic given $\widetilde A,\widetilde Y$, so each has conditional entropy $o(n)$ and their joint cost is $o(n)$.
But all three messages together leave only the private rate at vertex $k$.
It follows that $\mathbb E\dim J\le np_k+o(n)$.

Now take $W=L_*\cap L$ and $H=\widetilde H_0$.
By construction $W+TW=D_iW+D_jW\subseteq H$ and $\mathbb E\dim W\ge na-o(n)$.
Shrink $W$ if necessary to have expected dimension $na+o(n)$ and enlarge $H$ to have expected dimension $nh+o(n)$, using extra randomization if needed. This is possible since $v_0\le nh$.
These changes preserve $W+TW\subseteq H$ and the lower bound in \eqref{eq:quotbound}.
Write $a'=\dim W$, $r'=\dim H-a'$ and $s'=\dim(W+TW)-a'$.
Then $a'-s'=\dim(D_iW\cap D_jW)\le\dim J$, giving $\mathbb E(a'-s')\le n(a-s)+o(n)$ since also $s'\ge0$.
Applying \eqref{eq:flagbound} pointwise and using concavity gives
\begin{align*}
 n\max(h,a+u)&\le\mathbb E\dim U+o(n)\\
 &\le n(a-s)+D_{T_n}(\mathbb E r')+o(n)\\
 &=n(a-s+D_T(r))+o(n).
\end{align*}
Here $U$ is the invariant span of the resulting $H$.
This proves \eqref{eq:prefix} and completes the proof of \thmref{th:full}.

\subsection{An arbitrarily small change away from the face}\label{s:off}

The restriction \eqref{eq:faceall} matters even for scalar demands.
Over $\F_p$ take $b=1$, $T=\lambda$ in \eqref{eq:star}.
For every $\lambda\ne0,1$, the tests of \thmref{th:full} are identical, including after any relabeling, since there is one linear invariant factor.

\begin{corollary}\label{cor:off}
Let $t=\lceil p^{1/3}\rceil$. For primes $p>6^{1134}$, adding $7\log_p6$ to the common link of \eqref{eq:starbudget} gives a point in the rate region for $\lambda=t$ but outside that for $\lambda=2$.
It lies outside the linear rate closure for both.
\end{corollary}
\begin{proof}
For $\lambda=2$ the three inverse differences, up to signs and a common scale, are $2,1,2$.
Use their kernel in \eqref{eq:graphlower} with cover size two and $L_1=5$. The exponent at $R_*$ is at least $(2/3)/(1+54+53)=1/162$.
Now $7\log_p6<1/162$, so \lemref{le:exp} applies.

For $\lambda=t$, write $z$ for the least nonnegative representative of $t(t-1)X$. Take ordinary least residues
\[
 A=z\bmod(t-1),\qquad B=(-z)\bmod t
\]
and put $C=(z-tA-(t-1)B)/(t(t-1))$.
Then $C$ is integral, $-1\le C\le t+1$ and $X=A/(t-1)+B/t+C$ in the field.
Send $A,B,C$ on $14,24,34$, respectively.
Write the least representative of $Y+A/(t-1)$ as $tq+s$, $0\le s<t$.
Send $q$ on $123$ and $s,s+C,s+A+B$ privately.
Adding $tq$ to each private value and then adding $-A/(t-1),B/t,tC$, respectively, gives the three demands.
Each of the six small alphabets has size at most $3t$, the seventh at most $t^2$.
Thus each rate exceeds its budget by at most $\log_p6$ after block packing. Sending all excess publicly proves achievability in the closure.

For the linear bound, zero-error linear encoders admit linear decoding by factoring the demands through the observed maps. A linear code at $R_*$ has a linear success subspace.
In the notation of \eqref{eq:loss}, $w=n/3$ and $Y$ given $F,A$ is uniform on a coset of a fixed $v$-space $H$.
Thus $H(B_i\bmod H\mid F,A_{I_i})\le w-v=\eta$.
Since differences of the slopes are nonzero scalars, $X\bmod H$ given $F$ and all but one edge label has entropy at most $2\eta$.
By the chain rule
\[
 n-3\alpha-6\eta\le H(A\mid F,X\bmod H)\le v+a .
\]
Consequently $2n/3\le 3\alpha+5\eta+a\le6a$ by \eqref{eq:sumloss}.
Suppressing excess linear symbols and guessing zero as in \thmref{th:nine} therefore requires additional common rate at least $1/9$, also in the closure.
\end{proof}

\subsection{What independent products can hide}\label{s:products}

An independent product is a direct sum of the labeled subspaces. For complementary sources, the ranks of $g(T)$ add for each fixed polynomial $g$.
These ranks give a composition rule for \eqref{eq:prefix}, since
\[
 D_T(r)=\min_{g\ {\rm monic}}\{r\deg g+\rank g(T)\}.
\]
To see this, use the invariant factors $f_i$ to write $\dim\ker g(T)=\sum_i\deg\gcd(g,f_i)$.
Bounding each summand by the smaller degree gives one direction, and $g=f_{\lfloor r\rfloor+1}$ gives equality, with $f_{b+1}=1$.
Only degrees one and two need testing since $\max(r,u)+s\le\min(b,3r)$.
For $s>0$ use $s=g_i+g_j-r$ for a maximizing pair, so $u+s\le 2r$.
A product must use the same $g$ across all summands.

\begin{corollary}\label{th:product}
For every prime $p$ and $\ell\ge2$ there are two lists of $\ell$ sources over $\F_p$ such that each corresponding proper subproduct has identical optimal success exponents at every budget.
The full products have identical joint ranks, yet at \eqref{eq:starbudget} their exponents are zero and at least $2/89$, respectively.
\end{corollary}
\begin{proof}
Use \eqref{eq:star} and take $g=x^2-x+1$ for $p\ne3$ or $g=x^2+1$ otherwise.
These polynomials are square-free and nonzero at $0,1$.
Let a list $(j_1,\ldots,j_c)$ specify $T$ as the direct sum of multiplication by $x$ on $\F_p[x]/(g^{j_i})$.
Then $b=2\sum j_i$, and each root of $g$ has geometric multiplicity $c$.
Hence $w=3c-b$ adds, and the cuts are tight precisely when $w\le0$.

Put $n=\ell-1$. In both lists the first $n$ sources are $(1,1,1)$ with $w=3$.
For the last source take $n$ copies of $3$ in the first list, and replace one $3$ by $2,1$ in the second.
The last weights are $-3n$ and $3-3n$.
Proper subproducts either coincide or have nonpositive weight and identical ranks. Their exponent functions agree by \thmref{th:main}.

The full products have weights zero and three. In the second case $\dim\ker g(T)=2b/3+2$.
Modulo $g$ the inverses of $x,x-1$ are $1-x,-x$ for $p\ne3$ and $-x,x+1$ otherwise.
Including the identity, both coefficient rows in the basis $1,x$ have absolute sum two.
As in the triangle converse, \eqref{eq:graphlower} gives the asserted bound since $1+3\cdot18+2\cdot17=89$.
\end{proof}

\section{Discussion}\label{s:discussion}

Cut-set tightness depends on the largest geometric multiplicity in the complementary case. Individual rates on \eqref{eq:faceall} can distinguish Jordan block sizes, and the factor degrees also control delay.
Two questions remain. Can one characterize all rates for a complementary source failing the cut-set test, away from the faces studied here? Can the limit in \thmref{th:hyper} be replaced by a finite test for arbitrary missing sets?

\appendix
\section{Simultaneous Subspace Dimensions for the Graph Code}\label{a:matrix}

We prove \eqref{eq:simul} over the original prime field with the explicit length $n=d_0(K^2+1)a_0$ for $p^{a_0}\ge K2^{K-1}+2$.
The four-decoder bound in \thmref{th:main} uses separate direct constructions.

For each nonempty $J$ put $c=d_0h,\quad m_J=d_0(h|J|-u(J)+\Delta)$.
These are nonnegative integers and $c>0$.
Consider the space $\mathcal B_J$ of linear maps on $\F_p^J$ given by
\begin{equation}\label{eq:randommap}
 z\longmapsto\Big(\sum_{e\in J}z_e S_e y,\ Pz\Big),
\end{equation}
where $y\in V_0^{d_0}$, and $P$ is any matrix with $m_J$ rows.
Write $\mathcal B_J(D)$ for the span of all images of elements of $D$ by all these maps.
For $D\ne0$, $\dim\mathcal B_J(D)=d_0\dim W(D)+m_J\ge c\dim D$
by \eqref{eq:Wgraph} and the definition of $\Delta$.

Extend scalars to $\F_Q$, $Q=p^{a_0}$. The inequalities persist.
Indeed, $c\dim D-\dim\mathcal B_J(D)$ is supermodular on the subspace lattice. The sum of two maximizers is again a maximizer, so there is a unique largest one.
It is fixed by Frobenius. Its reduced row echelon basis is therefore defined over $\F_p$, where the inequality holds.

Write $s_0=K^2+1$. Form an $s_0$-by-$cs_0$ block matrix of independent uniform maps from $\mathcal B_J$ over $\F_Q$.
Use the \emph{same} independent uniform vectors $y$ at corresponding positions for all $J$, with independent uniform auxiliary matrices $P$.
We show that with positive probability all block matrices have full column rank.

For one $J$ choose a maximal chain of subspaces with $\dim\mathcal B_J(D)=c\dim D$, starting at zero.
Append the whole domain if needed.
Use this chain and the corresponding chain of image spaces to put all blocks in block triangular form.
On each diagonal quotient the induced family $\mathcal L$ satisfies $\dim\mathcal L(D)\ge c\dim D$, strictly for proper nonzero $D$ since equality would lift to an intermediate equality subspace.
Injectivity on these quotients suffices.

In one such quotient, a fixed nonzero tuple of $cs_0$ input vectors spanning $D$ maps to zero with probability $Q^{-s_0\dim\mathcal L(D)}$.
Block rows give independent uniform values on $\mathcal L(D)$.
There are at most $Q^{cs_0\dim D}$ input tuples spanning $D$.
For the whole quotient this contributes at most one to the expected number of nonzero kernel vectors. For each proper nonzero $D$ the contribution is at most $Q^{-s_0}$.
There are at most $Q^{K^2}$ subspaces, by listing at most $K$ generators with zero padding.
Hence the failure probability on this quotient is at most $(1+Q^{-1})/(Q-1)$, since a nonzero kernel contains at least $Q-1$ nonzero vectors.
There are at most $\sum_J|J|=K2^{K-1}$ diagonal quotients in total. The union bound is strictly less than one by the choice of $Q$.

Fix a successful draw and stack the $s_0$ vectors $y$ in each block column. Let $H$ be the span of these $cs_0$ stacks.
After deleting the $s_0m_J$ auxiliary rows, the block matrix for $J$ has column space $\sum_{e\in J}S_eH$ and rank at least $cs_0|J|-s_0m_J=d_0s_0(u(J)-\Delta)$.
If necessary extend $H$ to dimension $cs_0$, possible since $h\le b$.
Restriction of scalars to $\F_p$ multiplies all these dimensions by $a_0$ and gives \eqref{eq:simul}.

\section*{Acknowledgment and AI Disclosure}
OpenAI Codex was used extensively to develop the results, derive and write proofs in all sections and the Appendix, search the literature, program finite checks, produce the diagram, and draft and revise the text. Only Example~\ref{ex:binary} uses numerical enumeration.

\end{document}